\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A parity criterion from divisibility tests and rough quotients},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\E}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\NN}{\mathbb N}
\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}

\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}
\newcommand{\cL}{\mathcal L}
\newcommand{\Poi}{\operatorname{Poi}}

\newcommand{\ab}[1]{\left|#1\right|}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}

\newcommand{\bX}{\xi_X}
\newcommand{\sX}{\sigma_X}

\newcommand{\DQ}{\Delta_m}
\newcommand{\cm}{\mathfrak c}
\newcommand{\vomega}{\operatorname{ord}}

\newcommand{\cB}{\mathcal B}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cM}{\mathcal M}
\newcommand{\cV}{\mathcal V}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}

\newcommand{\ii}{\mathrm i}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eul}{\gamma}
\newcommand{\nuv}{\mathfrak m}

\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries A parity criterion from divisibility tests\\[3pt]
and rough quotients\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $m\asymp X^2$ carry nonnegative weights. Suppose the
counts of multiples of $ac$ have the densities of a fixed
quadratic irreducible over $\QQ$ in sums with arbitrary
separate coefficients of modulus at most one. We take
$a,c\le Xe^{-Z}$, $ac\le X^2e^{-W}$ and require an
$o(1)$ error for weights of total mass tending to one.

Let $U\to\infty$ with $U=o(\log X)$. If $Z,W=O(U)$,
we recover the mean of the Liouville function from a
single sum of $\lambda(a)\mu(r)$ over $ar=m$ with
$Xe^{-2U}\le a\le Xe^{-U}$ and all primes of $r$ above $e^U$.
The sum equals $e^{-\eul}$ times the mean up to $o(1)$.
More generally, with the primes of $r$ above $e^{\delta U}$,
the two vectors of exponents for $e^{\delta U}<p\le e^{TU}$,
$0<\delta<T$ fixed, admit independent Poisson models in
total variation, jointly with the Liouville and M\"obius
signs of $m$ and its smaller prime powers. We also obtain
a formula for the intersection of two divisor tails,
averaged over a common cutoff. If
$\max(Z,W)/U\to\infty$, the rough sum and the averaged
intersection can tend to zero
while the mean of Liouville tends to any prescribed value
in $[-1,1]$.

Distinguishing primes in a divisor sum yields a system of
equations for compactly supported distributions. We prove
that only a multiple of the derivative of a point mass can
occur. For quadratic values the sum over rough quotients
admits cancellation in a range where the required estimates
for multiples remain open.
\end{abstract}
\tableofcontents
\clearpage
\section{Recovering a mean sign from one interval of divisors}
\label{sec:parity}

Write $\lambda(m)=(-1)^{\Omega(m)}$, where $\Omega$ counts
prime factors with multiplicity. Suppose that $m$ is of
size $X^2$. For a parameter $U$ growing slowly with $X$,
count the factorizations
\begin{equation}\label{eq:first}
       m=ar,\qquad Xe^{-2U}\le a\le Xe^{-U},\qquad
                             P^-(r)>e^U .
\end{equation}
Here $P^-$ denotes the least prime factor, with $P^-(1)=\infty$.
Give each factorization the sign $\lambda(a)\mu(r)$,
where $\mu$ is the M\"obius function. The sum is
$\lambda(m)$ times the number of such factorizations
with $r$ squarefree. Some $m$ have no such factorization,
while others can contribute many times. When does this
operation preserve the mean of $\lambda$, up to a known factor?

A natural test for a sequence of integers is to count the
multiples of each $k$ in it. We write $k=ac$ and allow a
coefficient on each of $a,c$. We will recover the mean sign
even if the tests stop well short of counting the pairs
in \eqref{eq:first}. For example we can require both indices
to be at most $Xe^{-100U}$. The comparison factor will be
the same as if we had taken no signs at all.

\subsect{Divisibility tests}
Fix $P(n)=An^2+Bn+C\in\ZZ[n]$ with $A>0$ and nonsquare
discriminant. Write
\[
  \rho(k)=\#\{t\bmod k:P(t)\equiv0\bmod k\},\qquad
  L=\log X,\qquad U\to\infty,\quad U=o(L).
\]
Throughout the paper $A_m\ge0$ are supported on
$c_1X^2\le m\le c_2X^2$, where $0<c_1<c_2$ are fixed.
The weights may change with $X$. For $Z\ge0$, $W>1$ put
$Y=Xe^{-Z}$ and
\begin{equation}\label{eq:D}
 \cD(Z,W)=
 \sup_{|\alpha|,|\beta|\le1}
 \ab{\sum_{\substack{a,c\le Y\\ ac\le X^2e^{-W}}}
        \alpha(a)\beta(c)
   \left(\sum_{m:\,ac\mid m}A_m-\frac{\rho(ac)}{ac}\right)} .
\end{equation}
The supremum is over arbitrary complex coefficients
on the positive integers. Restricting to real coefficients
changes the supremum by at most a factor of four, by
expansion into real and imaginary parts. The weights on $m$ are fixed
before taking this supremum. Our hypothesis will be
\begin{equation}\label{eq:test}
          \max(Z,W)=O(U),\qquad \cD(Z,W)=o(1).
\end{equation}
Taking the two coefficients supported at $1$ gives
$\sum_m A_m=1+o(1)$. No rate of convergence in
\eqref{eq:test} is required.

\begin{thm}\label{th:rough}
Let $f=\lambda$ or $\mu$ and put $B_f=\sum_m A_m f(m)$.
Assume \eqref{eq:test}. For every fixed compact interval
$I\subset\R$ and $\delta>0$ we have
\begin{equation}\label{eq:rough}
 \sum_m A_m\!\sum_{\substack{ar=m,\ u_a\in I\\P^-(r)>e^{\delta U}}}
        f(a)\mu(r)
       =\frac{e^{-\eul}|I|}{\delta} B_f+o(1),
       \qquad u_a=\frac{\log(X/a)}U,
\end{equation}
where $\eul$ is Euler's constant. With the two signs
omitted the same formula holds with $1$ in place of $B_f$.
One can also replace $f(a)\mu(r)$ by $f(m)$.
\end{thm}

In particular the sum with the signs on any one interval
of positive length and at any one fixed $\delta$ tends
to zero if and only if $B_f$ does. For $f=\mu$ the product
$\mu(a)\mu(r)$ can be nonzero even when $\mu(m)=0$.

\subsect{The identities of the primes}
Write $\Sigma(m)=(\lambda(m),\mu(m))$. For a real $y\ge1$
let $m_{\le y}$ be the part of $m$ supported on primes
up to $y$, with all multiplicities. Fix
$0<\delta<T<\infty$ and write
\[
 v_p=\frac{\log p}U,\qquad J=(\delta,T],\qquad
 m_-=m_{\le e^{\delta U}},\qquad
 m_J=m_{\le e^{TU}}/m_- .
\]
Thus $m_J$ records the actual primes in the band, including
their exponents. Define a random integer
\[
         N=\prod_{v_p\in J}p^{N_p},\qquad
               N_p\sim\Poi(\rho(p)/p)
\]
with independent Poisson exponents. Let $N_1,N_2$ be
independent copies of $N$. The integer $N$ depends on $X$.
We write $\omega(j)$ for the number of distinct primes of $j$.

\begin{thm}\label{th:lists}
Assume \eqref{eq:test}. Put $\Xi_m=(\Sigma(m),m_-)$ and take
$I$ as in Theorem~\ref{th:rough}. Uniformly for complex tests with
$|H_X|\le1$ and $|G_X(\Xi,d,j)|\le 2^{\omega(j)}$, we have
\begin{align}
  \sum_m A_m H_X(\Xi_m,m_J)
    &=\sum_m A_m\E H_X(\Xi_m,N)+o(1),
                                                      \label{eq:single}\\
 \sum_m A_m\!\sum_{\substack{ar=m,\,u_a\in I\\P^-(r)>e^{\delta U}}}
      G_X(\Xi_m,a_J,r_J)
    &=\frac{e^{-\eul}|I|}{\delta}
       \sum_m A_m\E G_X(\Xi_m,N_1,N_2)+o(1).
                                                      \label{eq:lists}
\end{align}
Moreover
\begin{equation}\label{eq:squarefree}
                \sum_m A_m\mu(m)^2
                  =\prod_p(1-\rho(p^2)/p^2)+o(1).
\end{equation}
\end{thm}

For instance, on seeing $m_-$ one may choose any set
of primes in the band and ask whether one of them
divides $m$ and $\lambda(m)=-1$. In \eqref{eq:single}
one keeps $(\Sigma(m),m_-)$ together and draws the
entire vector of exponents on the band independently.
Indeed the supremum over $H_X$ is the sum of absolute
differences of the two mass functions, by choosing the
sign of each difference. Prime factorization identifies
the exponent vector with $m_J$. This is convergence in
total variation, with the same interpretation for the two
lists in \eqref{eq:lists} and even an extra weight there.
The signs may still depend on the primes up to
$e^{\delta U}$. Both $\delta$ and $T$ are fixed.
No rate of convergence of either mean sign is assumed.

For comparison, if we record just the list
$\omega_J(n)=\{v_p:p\mid n,\ v_p\in J\}$, the lists of
$N_1,N_2$ converge weakly to two independent Poisson
processes of intensity $d\nuv(v)=dv/v$ on $J$.
Indeed $\sum_{v_p\in J}\rho(p)/p\to\log(T/\delta)$
by \eqref{eq:primes}, also on subintervals, and repeated
primes have probability $o(1)$. Write $\Pi_J$ for
the limiting law of one list. Given its size, the points
are independent with common law $\nuv|_J/\nuv(J)$.
For instance the limiting probability of $j$ primes
in the second list and none in the first is
$(\delta/T)^2(\log(T/\delta))^j/j!$.
The distinction between convergence of logarithms
and the uniform assertion \eqref{eq:lists} will be
important in the proof.

\subsect{Two cutoffs}
All factorizations in this paper are ordered. For $z\in\R$ set
\[
               O_f(m,z)=\sum_{\substack{abc=m\\
                           a,c>\sqrt m\,e^{-z}}} f(a)\mu(c).
\]
This is the intersection of two tails of the identity
$f=f*\ind_{\NN}*\mu$, with $\ind_{\NN}$ the constant
arithmetic function one. The intersection is empty for
$z\le0$. Even when $z$ is large, $b$ must be smaller
than $e^{2z}$.
\begin{thm}\label{th:overlap}
Assume \eqref{eq:test}. For any fixed smooth compactly
supported function $\omega$ on $\R$,
\begin{equation}\label{eq:overlap}
       \int_{\R}\omega(s)\sum_m A_m O_f(m,sU)\dd s
            = B_f\int_0^\infty\omega(s)\dd s+o(1).
\end{equation}
The formula also holds with the two thresholds
$\sqrt m\,e^{-sU}$ replaced by $Xe^{-sU}$.
\end{thm}
The averaging over the common position is part of the
statement. It gives a weight with a jump of the normal
derivative along $a=c$. We will have to account for
oscillations between all three possible destinations
of a prime.

\begin{thm}\label{th:sharp}
Suppose $\max(Z,W)/U\to\infty$. For each $\vartheta\in[-1,1]$
there are weights as above on $X^2<m\le 2X^2$ such that
$\sum_m A_m=1+o(1)$, $\cD(Z,W)=o(1)$ and
\[
            B_\lambda=\vartheta+o(1),\qquad
            B_\mu=\vartheta\prod_p(1-\rho(p^2)/p^2)+o(1).
\]
On these same weights, for both signs, the left side of
\eqref{eq:rough} is $o(1)$ at every fixed $I,\delta$, and
\[
            \sup_{0\le z\le C_0 U}
                  \ab{\sum_m A_m O_f(m,z)}=o(1)
\]
for each fixed $C_0>0$. In \eqref{eq:D} one may even
sum the absolute errors over the pairs $a,c$.
\end{thm}

The examples come from the construction of
\cite[Theorem~5.1]{Near}. We prove the additional assertion
on rough quotients in Section~\ref{sec:separation}.
The scale $\max(Z,W)$ appears because in \eqref{eq:D}
one can replace $W$ by $\max(W,2Z)$ without changing
the domain. If the two left sides in \eqref{eq:rough}
and \eqref{eq:overlap} give cancellation and the Liouville
mean tends to a nonzero limit, then $\max(Z,W)/U$
must tend to infinity. Indeed a bounded subsequence
would contradict Theorem~\ref{th:rough}.

\subsect{Quadratic values}
For the concrete weights
\begin{equation}\label{eq:real}
             A_m=\frac1X\#\{X<n\le2X:P(n)=m\},
\end{equation}
one side of the comparison can be treated unconditionally.
Let $h(t)=-t\log t-(1-t)\log(1-t)$ for $0<t<1$ and put
\[
   \theta=1-\frac1{\log4},\qquad
   \eta_*=\frac{\log4-1}{\log4-h(\theta)}
                         =0.4861383053\ldots .
\]
\begin{thm}\label{th:real}
Let $0<\eta<\eta_*$ be fixed and $U=L^\eta$. For the
weights \eqref{eq:real} the left side of \eqref{eq:rough}
is $o(1)$. One can replace $\mu(r)$ by $\lambda(r)$ and
in either case insert any factor $\Phi_X(r)$ of modulus
at most one depending only on the valuations at primes
$p\le e^{TU}$, for fixed $T>\delta$. The estimate is
uniform in such factors.
\end{thm}
Theorem~\ref{th:real} uses the progression estimate of
\cite[Proposition~7.1]{Bands}. Section~\ref{sec:arithmetic}
gives the argument needed to retain $\Phi_X$ and change
the lower limit for the primes. In particular, if
\eqref{eq:test} holds for \eqref{eq:real} for one such
$\eta$, then both $\sum_{n\le X}\lambda(P(n))$ and
$\sum_{n\le X}\mu(P(n))$ are $o(X)$, by \eqref{eq:rough}
and dyadic summation. We omit the finitely many nonpositive
values. Condition \eqref{eq:test} for these weights
remains open, including for $P(n)=n^2+1$.

\section{What a distinguished prime records}\label{sec:example}

Fix $a$ and put $r=m/a$. A coefficient on $c$ in
\eqref{eq:D} sees every factorization $r=bc$. In logarithmic
coordinates the free variable is
\begin{equation}\label{eq:coordinates}
 u=u_a,\qquad w=u_c,\qquad t=\frac{\log b}{U}
          =u+w+x_m,\qquad x_m=\frac{\log(m/X^2)}U=O(1/U).
\end{equation}
For $u$ in a fixed bounded interval well above $Z/U$,
the tests include all sufficiently large fixed $t$.
At bounded $t$ the sign on $c$ has a useful effect.

\subsect{Two primes}
Suppose for the moment that $r=pq$ with distinct primes
and write $v=v_p$, $v'=v_q$. For a test $\phi$ on the
free variable,
\[
 \sum_{bc=r}\mu(c)\phi((\log b)/U)
          =\phi(0)-\phi(v)-\phi(v')+\phi(v+v').
\]
If we ask that $p\mid c$, the right side is just
$\phi(0)-\phi(v')$. In particular, multiplication by
$t$ in the first sum can be implemented by the following
operation. Choose a prime of $b$, move it to $c$, multiply
by the negative of its logarithm divided by $U$, and
translate the argument of $\phi$ by that same positive
logarithmic size. For $p$ this gives
$-v(\phi(v)-\phi(v+v'))$ and for $q$ it gives
$-v'(\phi(v')-\phi(v+v'))$. Their sum is the first
formula with $t\phi(t)$ in place of $\phi(t)$.

In the proof, $r$ may have many primes and need not be
squarefree. For a small prime power $p^j\Vert r$, the two
possible exponents in $b$ are $j$ and $j-1$. At Fourier
frequency $\xi$ their difference has modulus at most
$\min(2,|\xi|v_p)$. This lets us pass to the case where
$r$ has no very small prime. In that case squares in
a fixed band of the $v_p$ become negligible. We will
need to retain the joint law of the primes with the sign
$f(a)\mu(r)$ still attached to each pair.

\subsect{From one prime to a system of equations}
Let $d\nuv(v)=dv/v$ as before. In a Poisson list the
cost of distinguishing a point is $d\nuv(v)$, with the
remaining list unchanged. Thus the factor $v$ above
leaves $dv$. The limits $\cT_j$ of the sums with $j$
primes distinguished are distributions in $t$, depending
also on the sizes of these primes. After transformation
against $e^{zt}$ they satisfy
\begin{equation}\label{eq:preview}
   H'_j(z;\boldsymbol v)
           =-\int_0^\infty H_{j+1}(z;\boldsymbol v,v)e^{zv}\dd v,
                           \qquad \Re z<0.
\end{equation}
The test for $j$ primes appears to cost a factor growing
with the number of primes in $c$. The first difficulty is
to obtain a bound independent of $j$ in the limit,
starting with coefficients of modulus at most one.
The second is that \eqref{eq:preview} has no last equation
from which to work backwards.

For each fixed interval of $u$ in the region of the
tests, all the $\cT_j$ will have a common compact support.
This is where $W=O(U)$ is needed. Averages over one more
distinguished prime of very large size leave the system
unchanged in the limit. Under these conditions we show
that the solution of \eqref{eq:preview} has the form
$H_j(z;\boldsymbol v)=-qz$ for every $j$ with one scalar
$q$. The independent choice of a prime in each of two
factors then determines how $q$ can depend on position.
To identify it with the original mean sign, we must also
reach pairs for which both factors exceed $Y$.

\subsect{Keeping the primes themselves}
There is a second use for the asymmetry between the
two factors. The tests allow an arbitrary coefficient on
$a$. We will preserve in that coefficient the whole
integer $a_{\le e^{TU}}$. Moving all the primes of the
band from $r$ to $a$ then recovers $m_{\le e^{TU}}$.
Two evaluations give an equation for the conditional
mean of the sign. Adding an independent list of Poisson
exponents leaves this mean approximately unchanged.
After $k$ additions we can average a centered test over
the $k+1$ interchangeable lists. Its second moment falls
by the factor $1/(k+1)$ regardless of how many primes
are available. This will give total variation even for
observations that vary with $X$.

\subsect{Relation to sieve problems}
The parity examples of Selberg, described for instance in
\cite[Section~1.7.4]{Sieve}, preserve divisibility estimates
while selecting a sign of Liouville. Ford \cite{FordAS}
constructs examples for Bombieri's asymptotic sieve. In
the prime-producing sieves of Ford and Maynard
\cite{FMFifths}, a Type II test can carry coefficients
on two factors whose product is the whole integer. Here
the test of $ac\mid m$ leaves $m/(ac)$ free. In fact
the hypothesis \eqref{eq:test} is compatible with a
nonzero mean of Liouville, as we explain in
Section~\ref{sec:separation}.

Several recent preprints ask what extra information
forces the expected mass on primes. Reichardt \cite{Rei}
uses M\"obius cancellation on multiples. Aquila \cite{AquH,Aqu}
studies obstructions with twisted sums. Kovacich
\cite[Theorem~1]{Kov} gives an obstruction for tests
through any prescribed subpower level. H.~Li
\cite[Theorem~1.3]{HLi} varies the allowed number
of prime factors in the moduli of the signed tests.
In our problem the statistic to be recovered is a mean
sign. The signed observation in \eqref{eq:rough} imposes
a lower bound on every prime of one factor. In the
example for Theorem~\ref{th:sharp}, choosing between
the two factors doubles the intensity of a separate
set of primes, as in \cite{Near}.

A continuous version of these questions fixes the first
entries of a partition and sums over all completions.
Feng \cite[Theorems~1.1 and~1.4]{Feng} treats prescriptions
of signed averages. Under a lower bound on the size of each
part, \cite[Theorem~1.2]{FengFloor} gives an exponential
bound on the weight of the one-part partition from
ordinary completions. We discuss the relation between
the two operator arguments in Section~\ref{sec:rigidity}.

\subsect{Which prime factors are observed}
In Ford's Poisson approximation \cite[Theorem~1]{FPois}
the number of disjoint sets of primes is arbitrary.
Singleton sets already permit observations of the primes
themselves. See also \cite[Theorems~1 and~2]{FShift} for
shifted primes and \cite[Theorem~1.5]{CJY} for geometric
laws of multiplicities with nonuniform sampling.
Gorodetsky \cite[Theorem~2.3 and Corollary~2.5]{Goro}
gives total variation estimates for sieve sequences,
including divisibility indicators for polynomial values.
The term $D_2$ in his Theorem~2.3 contains individual
errors with weights including $2^{\omega(d)}$.
In Section~\ref{sec:profiles} we will use $s$ for the
small part and $d$ for exclusions, testing $sd\mid m$
with the two coefficients of \eqref{eq:D}. We then have
to treat the signed measure on pairs of factors.

For comparison, \cite[Theorem~1.2]{Visible} considers
a cofactor and the small primes of a neighbouring
integer under divisor weights. In
\cite[Theorems~1.1 and~1.2]{Joint} the signs are on
cofactors of consecutive integers and the observations
concern large primes. Estimating the sign of a small part
given the complementary factor, as in \cite{RoughParity},
uses a single cofactor formed by removing \emph{all}
primes up to a threshold. Here each admissible pair counts.

The polynomial Chowla conjecture in the case of
$n^2+1$ can be found in \cite[Conjecture~2]{CFMRS}.
For sign changes in polynomial sequences see
Ter\"av\"ainen \cite{Ter}. Wang \cite[Theorems~1.3, 1.4
and~1.7]{Wang} constructs sets of indices giving identical
divisibility counts up to a small level and opposite
Liouville signs on the actual values of $n^2+1$.
For cancellation of $\mu(n^2+h)$ on average over $h$
see Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorem~1.3]{GMPP}. For a fixed quadratic our
question is how to pass from the sign with the
multiplicity in \eqref{eq:first} to the sign on each
argument counted once.

\subsect{Order of proof}
Sections~\ref{sec:density}--\ref{sec:residual} obtain
positive estimates for the pairs and explain how to
change the location of their first factor. Sections~\ref{sec:powers}--\ref{sec:baseline}
control squares, obtain the positive comparison for
all small prime powers and construct a reference with
cancellation. Sections~\ref{sec:marked}--\ref{sec:identify}
recover the signed comparison, proving
Theorem~\ref{th:rough}. The operator argument in
Section~\ref{sec:rigidity} can be read independently.
Section~\ref{sec:exchange} proves Theorem~\ref{th:lists}.
Sections~\ref{sec:diagonal} and~\ref{sec:three} treat
the common cutoff. The last two sections give the
application to quadratic values and the matching examples.

\section{The local probabilities and two harmonic estimates}
\label{sec:density}

We begin with the positive counts. The law of the primes
in a pair $ar=m$ will be different from their law in $m$
counted once. We give the formulas at prime powers, as
the content of $P$ may be greater than one.

Write $\chi$ for the primitive quadratic character of the
field of discriminant class $B^2-4AC$. The root count
$\rho$ is multiplicative. At primes outside a fixed finite
set, called good primes, $\rho(p^j)=1+\chi(p)$ for $j\ge1$.
At every prime $\rho(p^j)\ll_P1$, uniformly in $j$. For
the exceptional primes complete the square. Once the
precision exceeds the valuation of the discriminant,
any square root of the discriminant has a fixed valuation
and one has at most four unit square roots at the remaining
precision. The lifts and the passage back through
$2An+B$ cost a factor bounded in terms of $P$.
Consequently $\rho(k)\ll_P\tau(k)$, where $\tau$ counts
positive divisors.

\subsect{Two valuations}
For each $p$ set
\[
  w_{p,j}=\rho(p^j)p^{-j},\quad
  Z_p=\sum_{j\ge0} w_{p,j},\quad
  g(p^i)=\frac{1}{Z_p}\sum_{l\ge i}w_{p,l}.
\]
Extend $g$ multiplicatively. The $w_{p,j}$ are
nonincreasing by counting lifts. Take independent pairs
$(V_p,W_p)$ at distinct primes, with
\begin{equation}\label{eq:law}
  \PP(V_p=i,W_p=j)
       =\frac{w_{p,i+j}-w_{p,i+j+1}}{Z_p}\qquad(i,j\ge0).
\end{equation}
Summing twice gives
$\PP(V_p\ge i,W_p\ge j)=g(p^{i+j})$, including total
mass one. For $y\ge2$ write
\[
     V=\prod_{p\le y}p^{V_p},\qquad R_0=\prod_{p\le y}p^{W_p}.
\]
For $e,d$ with no prime above $y$,
$\PP(e\mid V,\, d\mid R_0)=g(ed)$.
In this notation the bars inside the probability denote
divisibility. At a good prime, conditional on any value
of $V_p$ of positive probability, the chance of
$W_p\ge1$ is at most $2/p$. Indeed the conditional tail
at $j$ is $w_{p,i+j}/w_{p,i}$. The same statement holds
when the two coordinates are exchanged. In particular
\begin{equation}\label{eq:absence}
     \PP(W_p=0)=Z_p^{-1},\qquad
     g(p)=\rho(p)/p+O_P(p^{-2}).
\end{equation}

\begin{lem}\label{lem:harmonic}
There is a constant $c_P>0$ with
\begin{equation}\label{eq:rho}
    \sum_{j\le H}\rho(kj)=c_P k g(k)H
                      +O_P(\tau(k)^{C_P}\sqrt H\log(2H)),
                    \qquad H\ge1.
\end{equation}
Moreover
\begin{equation}\label{eq:mert}
              \prod_{p\le y} Z_p\sim e^\eul c_P\log y .
\end{equation}
\end{lem}
\begin{proof}
Put $\mathcal Z(s)=\zeta(s)L(s,\chi)$ and
$R_\chi=\ind_{\NN}*\chi$. The hyperbola method with
the bounded partial sums of $\chi$ gives
$\sum_{n\le H}R_\chi(n)=L(1,\chi)H+O_P(\sqrt H)$.
In the series of $\rho(kj)$ in $j$ extract $\mathcal Z$.
At a good prime not dividing $k$ the correction factor
is $1-p^{-2s}$. At a good prime dividing $k$ it vanishes
identically if $\chi(p)=-1$, and otherwise is
$2(1-p^{-s})$. At the finitely many other primes the
coefficients of the correction are uniformly bounded
by the prime power estimate. The sum of the absolute
correction coefficients with weights $l^{-1/2}$ up to
$H$ is therefore $O_P(\tau(k)^{C_P}\log(2H))$,
using the harmonic sum on squares. This also bounds the
completed tail with weights $l^{-1}$ by
$O_P(\tau(k)^{C_P}H^{-1/2}\log(2H))$ by dyadic summation.
Convolution gives \eqref{eq:rho}, since for $p^i\Vert k$
the local factor at one relative to $k=1$ is
$p^i g(p^i)$. For $k=1$ the residue $c_P$ is positive
by $L(1,\chi)>0$ and the absolutely convergent product
of positive correction factors. Mertens' theorem and
the Euler product for $L(1,\chi)$ taken in order of the
primes give \eqref{eq:mert}.
\end{proof}

We use the prime number theorem for fixed moduli in its
classical form with error $O_P(x\exp(-c\sqrt{\log x}))$,
and its M\"obius form for $\mu$ and $\mu\chi$.
For the zero-free region and the prime number theorem
see \cite[Chapter~5]{IK}. To recall the M\"obius deduction,
take $x$ half-integral and truncate Perron's formula for
$1/\zeta$ or $1/L(\cdot,\chi)$, on $1+1/\log x$ at
height $H=\exp(\sqrt{\log x})$. Bounded coefficients
give an error $O(x(\log x)^2/H)$. In a sufficiently
narrow classical region to the right of $1-c_P/\log H$
up to height $H$, both reciprocals are
$O_P((\log H)^{O(1)})$.
Here the character is fixed, so the region can be
narrowed to exclude any exceptional real zero.
Moving the line to this boundary gives the asserted
error, decreasing $c$ if necessary.
In particular, for a constant $c'_P$,
\begin{equation}\label{eq:primes}
      \sum_{p\le y}\frac{\rho(p)}p
       =\log\log y+c'_P+O_P(\exp(-c\sqrt{\log y})).
\end{equation}
Throughout, a positive $c$ in exponential bounds can
decrease from one occurrence to the next.

\subsect{Why the pair law occurs}
For $e,d\le X^{9/10}$ and an interval $I$ in a fixed
compact set, partial summation in \eqref{eq:rho} gives
\begin{equation}\label{eq:harmonic}
 \frac1{ed}\sum_{u_{ej}\in I}\frac{\rho(edj)}j
   =c_P U|I|\,g(ed)
             +O_P\left(\frac{\tau(ed)^{C_P} L}{ed}X^{-1/25}\right).
\end{equation}
Indeed the lower endpoint in $j$ is at least
$X^{1/10-o(1)}$. This explains the probability in
\eqref{eq:law}. The estimate is valid with either
endpoint convention. It also holds with the same error
if the interval moves but has bounded length and
$X^{0.99}\le ej\le X^{1.01}$ throughout.
The sum of the errors over $e,d$ is $o(1)$, by the
bound $\sum_{n\le X^2}\tau(n)^h/n\ll_h L^{O_h(1)}$
for fixed $h\ge0$, obtained by an Euler product.

\section{A sieve comparison with bounded coefficients}
\label{sec:sieve}

Fix a constant $\nu>1$ so large that $Z,W\le \nu U$.
Put $Y_0=Xe^{-\nu U}$. Our tests imply
\begin{equation}\label{eq:rectangle}
 \sup_{|\alpha|,|\beta|\le1}
 \ab{\sum_{a,c\le Y_0}\alpha(a)\beta(c)
   \left(\sum_{m:\,ac\mid m}A_m-\frac{\rho(ac)}{ac}\right)}=o(1).
\end{equation}
Indeed, restrict both coefficients in \eqref{eq:D}
to this interval. All the products automatically meet
the constraint there. Conversely, the rectangle is the
case $Z=W=\nu U$ of our hypothesis. We shall work with
\eqref{eq:rectangle} throughout the positive direction of
the argument.

Fix a compact interval
$I_0\subset(\nu,\infty)$. For $I\subset I_0$ an interval
write
\[
           \cL_I(F)=\sum_m A_m\sum_{\substack{ar=m\\u_a\in I}}
                                                   F(a,r).
\]
Our first samples will have $u_a$ in $I_0$. We will
later remove this restriction. For $D=X^{9/10}$ we have
\begin{equation}\label{eq:shorttest}
 \sup_{|\alpha|,|\beta|\le1}
 \ab{\sum_{\substack{u_a\in I_0\\ d\le D}}
     \alpha(a)\beta(d)
       \left(\sum_{m:\,ad\mid m} A_m-\frac{\rho(ad)}{ad}\right)}
                                                   =o(1)
\end{equation}
by \eqref{eq:rectangle}. If $d\mid r$,
we can use this estimate for $ad\mid m$.
We will need products of more divisibility conditions
than we can simply expand under $d\le D$. In addition,
the total weight of the pairs can be of order $U$, and
sieving can reduce this weight to order one.

\begin{prop}\label{prop:products}
Let $\log y=o(L)$ with $y\to\infty$.
At primes $p\le y$ take products $A'(a)$, $B'(r)$ of
nonnegative functions of the valuations, with value
one at valuation zero. For $A'$ take factors
$1-\theta_p\ind_{E_p}$, $0\le\theta_p\le1$, where $E_p$
is one of $p\mid a$, $p\Vert a$, $p^2\mid a$. For $B'$
allow the same choices, and the following values at
degree $j\ge1$:
\begin{equation}\label{eq:threechoices}
                 w_p,\qquad w_p+j-1,\qquad 0\le w_p\le2 .
\end{equation}
Then uniformly in these choices and $I$,
\begin{equation}\label{eq:products}
   \cL_I(A'B')\le (1+o(1))c_P U|I|\E[A'(V)B'(R_0)]+o(1).
\end{equation}
There is equality in the sense of the corresponding
two-sided estimate if $A'=1$ or if both products consist
only of the exclusion factors $1-\theta_p\ind_{E_p}$.
\end{prop}

The two errors in \eqref{eq:products} play different
roles. The relative error can come from a sieve bound
with $L/\log y$ tending to infinity arbitrarily slowly.
The additive error comes from a bounded number of
uses of \eqref{eq:shorttest} and an elementary remainder
in \eqref{eq:harmonic}.

\subsect{First separate the positive sums}
By interpolation at each prime in \eqref{eq:threechoices}
we may take $w_p=0,1,2$. We can also take
$\theta_p=0,1$. Use $B'(r)=M(r)N(r)$, where
\[
     M(r)=\sum_{d\mid r} b(d),\qquad
                   N(r)=\prod_p(1-\ind_{E_p(r)}).
\]
Here $b$ is multiplicative, with $b(p^j)$ equal to one
for the allowed degrees in the table and zero otherwise.
For $p>y$ only degree zero is allowed and there is no
exclusion. The first six rows give the cases of
\eqref{eq:threechoices}.

\begin{center}
\begin{tabular}{ccc}
\hline
value at $j\ge1$ & allowed degrees & excluded event\\
\hline
$0$ & $0$ & $p\mid r$\\
$1$ & $0$ & none\\
$2$ & $0,1$ & none\\
$j-1$ & $0,3,4,\dots$ & $p\Vert r$\\
$j$ & $0,2,3,\dots$ & none\\
$j+1$ & all & none\\
$\ind_{j=1}$ & $0$ & $p^2\mid r$\\
$\ind_{j\ne1}$ & $0$ & $p\Vert r$\\
\hline
\end{tabular}
\end{center}

For example, the fourth row assigns one to degree two,
zero to degree one and $j-1$ to degree $j\ge3$.
It is the only row in which we need both a positive
degree in $d$ and an exclusion. For each fixed $d$ with
$b(d)=1$ we can omit exclusions at $p\mid d$, as they
cannot occur when $d\mid r$. Expanding the other
exclusions will only use degrees one and two. Thus
from the product of $d$ and the divisor contributed by
the exclusions we can recover both divisors. We will
use this to keep all coefficients bounded by one.

\begin{lem}\label{lem:stop}
Suppose $r\le X^{1.01}$ and choose $d$ uniformly among
the divisors counted by $M(r)$. For any set of primes
$\cJ$ write $d_{\cJ}$ for the part of $d$ supported there.
If $0\le x\le L/20$, then, whenever the conditioning
event has positive probability,
\[
   \E(\log d\mid\log d_{\cJ}>x)
                      \le x+\tfrac35\log r+2\log y .
\]
In particular the conditional probability of
$d\le D_1=X^{4/5}$ is at least $1/10$ for large $X$.
\end{lem}
\begin{proof}
The degrees at different primes are independent.
At $p^j\Vert r$ the mean degree is at most $3j/5$.
For the choices $0,3,\ldots,j$ with $j\ge3$, this is
\[
          \frac{(j-2)(j+3)}{2(j-1)}\le\frac{3j}5 ,
\]
equivalent to $(j-5)(j-6)\ge0$. Including degree two
here does not increase the mean when $j\ge4$.
For $j\le3$ and for the other sets of degrees the bound
follows by averaging directly.

Read the choices in $\cJ$ in order and stop at the
prime which takes the sum of logarithms above $x$.
If the previous sum is $z$, then, given this prefix and
the stopping prime $p$, its degree is uniform on the
allowed choices above $(x-z)/\log p$. These form an
interval of consecutive integers with first term at
most $(x-z)/\log p+3$ and last term at most $j$.
Thus the mean log contribution through the stopping
prime is at most $x+j\log p/2+2\log y$. The remaining
primes keep their original means. This proves the
bound and the last assertion follows by Markov's
inequality.
\end{proof}

Since $r=m/a\le X^{1.01}$ for $u_a\in I_0$ and large $X$,
the lemma with all primes gives, for
$M_1(r)=\sum_{d\mid r,\,d\le D_1}b(d)$,
\begin{equation}\label{eq:M}
        M_1(r)\le M(r)\le M_1(r)
              +10\sum_{\substack{d\mid r\\X^{1/20}<d\le D_1}} b(d).
\end{equation}

\subsect{The exclusions}
For each $d$, omit the indicated exclusions at $p\mid d$
and handle exactly those at the bad primes and at $p\le5$.
In the ranges
\[
      2^{-i-1}\log y<\log p\le2^{-i}\log y,\qquad i\ge0,
\]
use inclusion-exclusion up to
$n_i=2\lceil\sqrt{L/\log y}+i\rceil$ events for an
upper bound $U_i$ and up to $n_i+1$ for a lower bound
$L_i$. In particular $U_i\ge0$. Omitting from the
notation the common factor for events handled exactly,
we have the following bounds on $N$ for $d\mid r$:
\begin{equation}\label{eq:sieve}
          N^+=\prod_i U_i,\qquad
          N^-=\prod_i U_i-\sum_i(U_i-L_i)\prod_{l\ne i}U_l .
\end{equation}
Indeed, telescope the difference between $\prod U_i$ and
the product of the true nonnegative factors. The extra
term at $i$ has exactly $n_i+1$ events in this range and
at most $n_l$ in every other range. The terms are therefore
disjoint as sets of events. Each $p\Vert r$ uses
$\ind_{p\mid r}-\ind_{p^2\mid r}$, with no other choice
of event at the same prime. All the coefficients in the
divisibility expansions have modulus at most one.
The logarithms of the indices are at most
\[
                O_P(1)+2\log y\sum_{i\ge0}(n_i+1)2^{-i}=o(L).
\]
In conjunction with the table, the products of indices
are at most $D_1X^{o(1)}\le D$, still with coefficients
of modulus at most one for each of the sums in
\eqref{eq:M} treated separately.

In the law \eqref{eq:law}, condition first on $V$ and
$d\mid R_0$. At remaining good primes $p>5$ the events
are independent, with probabilities at most $2/p$.
In each range their sum is bounded by an absolute
constant $C$ by Mertens' theorem, and the probability
of no event is bounded below. The expectation of
$U_i-L_i$ is at most $C^{n_i+1}/(n_i+1)!$. Summing
these bounds gives $o(1)$. It follows by taking products
in \eqref{eq:sieve} that both bounds have the same
expectation as the true product up to relative error
$o(1)$, uniformly in the conditioning. Events treated
exactly may make all three expectations zero. We have
the same control on the first coordinate given the
second.

\begin{proof}[Proof of Proposition~\ref{prop:products}]
For the upper bound on $B'$ use \eqref{eq:M} and the
upper bound in \eqref{eq:sieve} for each $d$. For the
lower bound use $M_1$ with the lower bound for each $d$.
Apply \eqref{eq:shorttest} with the factor $A'(a)$ on
the first coordinate. We describe the resulting reference
sum before taking out $A'(a)$.

If $\rho(a)=0$, then $\rho(ad)=0$ for every $d$.
Otherwise the values
\begin{equation}\label{eq:given}
           \frac{\rho(ad)}{\rho(a)d}\qquad(d\ge1)
\end{equation}
are the probabilities of divisibility by $d$ under a
product law on the valuations. They are multiplicative
in $d$ and nonincreasing to zero on the powers of each
prime by counting lifts. Thus, for each fixed $a$, the
reference for the upper bound on $B'$ is $\rho(a)/a$
times the expectation of a nonnegative function.
At this point we can replace $A'(a)$ by its own upper
bound $A^+$ from \eqref{eq:sieve}.

Expand the two polynomials and apply \eqref{eq:harmonic}
to each pair of indices. The errors sum to $o(1)$.
By the cumulative probabilities in \eqref{eq:law},
this gives the expectation of the same polynomials
at $V,R_0$ times $c_PU|I|$. Condition on $V$ to undo
the sieve bounds on the second coordinate, summing over
$d$ with $b(d)=1$. This costs a relative error $o(1)$
since $A^+\ge0$. Next condition on $R_0$ to undo the
sieve on the first coordinate, again with a relative
error $o(1)$. For the lower bound when $A'=1$, only the
first step is needed. When both products consist of
exclusions, write $B^-=B^+-(B^+-B^-)$ in the reference.
Apply the lower bound $A^-$ with the first term and
the upper bound $A^+$ with the second. Both companions
are nonnegative before their subtraction. Equivalently,
the lower estimate in the model uses
\[
           A^+B^+-(A^+-A^-)B^+-A^+(B^+-B^-).
\]
Its two errors have the same uniform relative control.

It remains to justify the cut in \eqref{eq:M} inside
the expectation. Give $(V,R_0,d)$ with $d\mid R_0$ the
additional weights $A'(V)N(R_0)b(d)$. If the total
is zero there is nothing to show. Otherwise normalize
to total mass one. The degrees in $d$ are independent.
At a good prime $p>5$ their expectation is $O_P(1/p)$,
since the local mass is bounded below by
$\PP(V_p=W_p=0)$ and the numerator is at most
$\sum_{j\ge1}j(j+1)\PP(W_p=j)$. At the finitely many
other primes we have finitely many possibilities with
finite mean, using the endpoint choices in the table
and in $A'$. Thus $\E\log d\ll_P\log y=o(L)$ and
$\PP(d>X^{1/20})=o(1)$. This proves the claimed relative
bounds for the exact expectations. Interpolation gives
the proposition.
\end{proof}

\subsect{Two useful consequences}
Fix $T\ge1$ and put $y=e^{TU}$. For
$B'(r)=\prod_{p\mid r,\,v_p\le T} w_p$ with $0\le w_p\le2$
put
\begin{equation}\label{eq:cost}
                  H(w)=\exp\left(\sum_{v_p\le T}
                                            w_p\rho(p)/p\right).
\end{equation}
By \eqref{eq:absence} and \eqref{eq:mert},
$U\E B'(R_0)\ll_{P,T} H(w)$.
Indeed one extracts the factor $\prod_{p\le y} Z_p^{-1}$,
and the remaining factors are
$1+w_p(\rho(p)/p+O_P(p^{-2}))$.
For $w_p=\min(2,|\xi|v_p)$ this gives
\begin{equation}\label{eq:xi}
 F_\xi(r)=\prod_{\substack{p\mid r\\v_p\le T}}
                       \min(2,|\xi|v_p),\qquad
 \cL_I(F_\xi)\ll_{P,I_0,T} (1+|\xi|)^2+o(1).
\end{equation}
Use Chebyshev's bound up to $v_p\le1/(1+|\xi|)$ and
\eqref{eq:primes} above. The same bound holds when
$w_p$ is increased to
$\max(w_p,\min(2,\sqrt{|\xi|v_p}))$, by summing
$\sqrt{\log p}/p$ on the first range. Thus
\begin{equation}\label{eq:suppress}
 \cL_I(F_\xi\ind_{P^-(r)\le e^{\delta U}})
     \ll\min(1,\sqrt{|\xi|\delta})\big((1+|\xi|)^2+o(1)\big).
\end{equation}
The errors are uniform in frequency and $0<\delta<T$.
Changing the factors to $2$ on any fixed compact band
in $(0,T]$ costs only a constant in \eqref{eq:xi}
and in \eqref{eq:suppress} for $\delta$ below the band.

For the other consequence, impose $P^-(r)>e^{\delta U}$,
where $0<\delta<T$ is fixed. Under the positive measure
of $\cL_I$, the law of $(u_a,\omega_J(a),\omega_J(r))$
on this event converges, without further normalization, to
\begin{equation}\label{eq:positive}
                 \frac{c_*}{\delta}\ind_I(u)\dd u
                  \otimes\Pi_J\otimes\Pi_J,\qquad
                        c_*=e^{-\eul},\quad J=(\delta,T].
\end{equation}
To see this take generating functions with parameters
in $[0,1]$ constant on finitely many subintervals of
$J$ in each coordinate. Use Proposition~\ref{prop:products}
on products of exclusions. The initial absence contributes
$\prod_{p\le e^{\delta U}}Z_p^{-1}$, and the remaining
factors at parameters $z_1,z_2$ are
\[
               1+(z_1+z_2-2)\rho(p)/p+O_P(p^{-2}).
\]
Equations \eqref{eq:mert} and \eqref{eq:primes} give
\eqref{eq:positive} on these generating functions.
They determine the laws of counts, with tightness for
example by letting parameters increase to one.
Subdividing the intervals gives convergence against
continuous tests at each pair of sizes. The probability
laws have no atoms at endpoints. The same reasoning
applies with initial absence required in $a$ instead
of $r$ for bounded tests.

On the displayed event, the mass with a square in
either factor at a prime in $J$ is $o(1)$, by the
same calculation with the additional exclusion $p^2\mid n$.
The mass with a prime common to the two lists is also
$o(1)$ by the continuous, independent limits.
Finally the total with weight $2^{|\omega_J(r)|}$
converges to its predicted value, using $A'=1$ and
parameter two on $r$. Subtract the totals for lists
of bounded sizes before increasing the bounds.
This gives uniform integrability of $2^{|\omega_J(r)|}$
in the limit. The calculation does not give the same
assertion with an additional power of the list size.

\section{Moving a prime into the second factor}
\label{sec:exterior}

We now take $I$ in any fixed compact interval $I_0$ of
the real line. The proof of Proposition~\ref{prop:inside}
used $u_a>\nu$ to enter the test range in \eqref{eq:D}.
If $u_a\le\nu$, a prime $p$ of $a$ with $v_p$ sufficiently
large provides another way to enter it. Replace $(a,r)$ by
$(a/p,pr)$. The new first coordinate is $u_a+v_p$.
We need uniform bounds for the cost of this operation
even when $v_p$ can grow with $X$.

\subsect{Products to be estimated}
Fix $T\ge1$. We will use the products
$A'(a)B'(r)$ from Section~\ref{sec:sieve} with factors
$A_j(p),B_j(p)$ at valuation $j$. For $v_p>T$ or
$j=0$ both factors are one. Elsewhere we first take
\begin{equation}\label{eq:ordinary}
                 A_j(p)=1,\qquad B_j(p)=w_p,\qquad
                                      0\le w_p\le2 .
\end{equation}
To deal later with a weight depending on $\max(u,w)$,
we also allow a set $\cJ$ of primes with $v_p\le T$
on which these choices are replaced by
\begin{equation}\label{eq:special}
  A_1(p)=z_p,\qquad A_j(p)=1\ (j\ge2),\qquad
       B_j(p)=j+z_p\ (j\ge1),\qquad 0\le z_p\le1 .
\end{equation}
For $n\ge1$ let $n_{\cJ}$ denote its part supported
on $\cJ$. Define
\begin{equation}\label{eq:H}
 H=\exp\left(
  \sum_{\substack{v_p\le T\\p\notin\cJ}} w_p\frac{\rho(p)}p+
          \sum_{p\in\cJ}2z_p\frac{\rho(p)}p\right).
\end{equation}
In particular \eqref{eq:cost} is the case $\cJ=\varnothing$.
The product law \eqref{eq:law} gives
\begin{equation}\label{eq:Ucost}
                         U\E A'(V)B'(R_0)\ll_{P,T} H .
\end{equation}
Indeed, compare each factor with $Z_p^{-1}$.
The contributions of total degree at least two are
$O_P(p^{-2})$ and the coefficient of $\rho(p)/p$ in
the ratio is $A_1(p)+B_1(p)-1$. Use \eqref{eq:mert}.
This argument also bounds $U\E A'(V)B'(R_0)$ by a
constant times $H$ if $z_p=1$ on $\cJ$ and we replace
$A_j(p)$ there by $j+1$, provided we increase the
coefficient $2z_p$ to $3$ on that set.

\begin{prop}\label{prop:all}
Uniformly in \eqref{eq:ordinary} and \eqref{eq:special},
\begin{equation}\label{eq:all}
                      \cL_I(A'B')\ll H+o(1).
\end{equation}
Suppose $\cJ$ has $v_p\le h$ with $0<h\le1$,
$hU\to\infty$ and all $z_p=1$. Then, with the
coefficient $2$ on $\cJ$ increased to $3$ in
\eqref{eq:H}, for fixed $\kappa>0$ we have
\begin{equation}\label{eq:tail}
      \cL_I(A'B'\ind_{\log m_{\cJ}>\kappa U})
                      \ll_\kappa e^{-\kappa/(12h)} H+o(1).
\end{equation}
The implied constants may depend on $P,I_0,T,\nu$ and the
support constants for $m$.
\end{prop}

We allow the harmless increase to $3$ in the tail bound,
where a saving exponential in $1/h$ will be available.
Fix an integer $\Lambda>\nu+\sup_{u\in I_0}|u|+T+3$
and put $\sigma=1/1000$. If it exists, choose the
smallest prime $p\mid a$ with $v_p>\Lambda$.

\begin{lem}\label{lem:outside}
For any integer $R\ge\Lambda$, the part of
\eqref{eq:all} with the chosen prime satisfying
$e^{RU}<p\le X^\sigma$ is
\begin{equation}\label{eq:outside}
                     O_{\Lambda}\big(H\Lambda/R\big)+o(1).
\end{equation}
For the same pairs \eqref{eq:tail} holds.
\end{lem}

\begin{proof}
Put $a'=a/p$, $r'=pr$. The two products have not changed.
For $k\ge R$ consider the primes $p\le X^\sigma$ with
$k<v_p\le k+1$. The conditions on $a'$ include
\[
  u_{a'}\in I+[k,k+1],\qquad
                  v_l\notin(\Lambda,k]\quad\text{for all primes }l\mid a'.
\]
Write $\alpha_k(a')$ for the indicator of these conditions
times $A'(a')$. We have $X^{0.99}\le a'\le Y_0$ and
$r'\le X^{1.01}$ for $X$ large. The required contribution
is at most
\begin{equation}\label{eq:dyad}
 \sum_k\sum_m A_m\!\sum_{a'r'=m}
           \alpha_k(a')B'(r')\sum_{\substack{p\mid r'\\
                     k<v_p\le k+1,\ p\le X^\sigma}}1 .
\end{equation}

\subsect{One use of the error bound}
Apply the upper sieve in Section~\ref{sec:sieve} to $B'$,
using $11M_1$ in \eqref{eq:M}. This gives a nonnegative
majorant on the range in question. Its divisibility
expansion has coefficients of modulus at most 11 with
indices $d\le X^{4/5+o(1)}$ supported on primes with
$v_l\le T$. Multiplication by the last sum in
\eqref{eq:dyad} changes this to a test of $pd\mid r'$.
The index $pd$ identifies the prime $p$ as its largest
prime factor. Thus the new coefficients $\beta_k(pd)$
still have modulus at most 11 and their supports for
different $k$ are disjoint.

The $\alpha_k$ overlap at most $O_{I_0}(1)$ times.
For independent fair signs $\epsilon_k$, take
$\sum\epsilon_k\alpha_k$ and $\sum\epsilon_k\beta_k$,
divided by their bounds, as coefficients in \eqref{eq:rectangle}.
All pairs of the supports are in its domain, since
$pd\le X^{4/5+\sigma+o(1)}$ and $Z,W=o(L)$.
Taking expectations over the signs retains exactly the
terms with matching $k$. We can therefore replace the
counts of multiples by the reference with an error
$o(1)$ for the whole sum.

\subsect{The reference}
For each $a'$, \eqref{eq:given} expresses the contribution
from the second coordinate as a nonnegative expectation
times $\rho(a')/a'$. In fact the upper polynomials are
nonnegative on all valuations, including those outside
the original size range. Use the upper sieve for $A'(a')$
and a separate one for the exclusions on $(\Lambda,k]$.
For the latter split the logarithms at $2^{-i}kU$
as in \eqref{eq:sieve} but take $n_i=2(i+1)$. The
indices are at most
\[
          \exp\left(kU\sum_{i\ge0}2(i+1)2^{-i}\right)
                                       \le X^{8\sigma}.
\]
In the reference model its expectation is at most
a constant times the probability of absence. Indeed
the relative factors are at most
$1+C_0 C_1^{2i+1}/(2i+1)!$ by the same estimate
of the omitted terms. The two sieves on $a'$ use
disjoint sets of primes.

Apply \eqref{eq:harmonic} with the resulting two
indices, including $p$ on the second side. Its errors
are still $o(1)$ after summing over $O(L)$ values of
$k$. In the product law, withdraw the upper sieve
polynomials on the primes up to $e^{TU}$ as in the
proof of Proposition~\ref{prop:products}, now simply
allowing all the positive divisors in $M$. The cost
including $U$ is $O(H)$ by \eqref{eq:Ucost}.
The two independent costs at larger primes are
\[
         \prod_{\Lambda<v_l\le k} Z_l^{-1}\ll\Lambda/k,
         \qquad
         \sum_{k<v_p\le k+1}g(p)\ll 1/k
\]
by \eqref{eq:mert}, \eqref{eq:absence} and Chebyshev's
bound. The interval length is bounded. Summing over
$k\ge R$ proves \eqref{eq:outside}. Interpolation
on the first and second coordinates can be done
independently, as the estimates before \eqref{eq:Ucost}
are for nonnegative expectations.

\subsect{The extra restriction}
For \eqref{eq:tail}, one of $a'_{\cJ},r'_{\cJ}$ has
logarithm exceeding $\kappa U/2$. In the latter case the
degrees allowed in $M$ on $\cJ$ are unrestricted.
Complementation shows that at least half the choices
have $\log d_{\cJ}>\kappa U/4$. By Lemma~\ref{lem:stop}
we can use 20 times the sum over such $d$ with $d\le D_1$
in place of $11M_1$. For the restriction on $a'_{\cJ}$,
keep its indicator in $\alpha_k$ and only majorize it
in the reference at fixed $a'$. By the same reasoning it
is bounded by 20 times
\[
      \sum_{\substack{e\mid a'_{\cJ},\, e\le D_1\\
                                      \log e>\kappa U/4}}1 .
\]
This imposes no other condition on these primes,
since $A'(a')=1$. The support on the first side is now
at most $X^{4/5+8\sigma+o(1)}$, so \eqref{eq:harmonic}
still applies. The signs in $k$ work as before.

In the resulting product law we can restore the positive
divisors of all sizes still satisfying the lower bound.
Use the weight $d_{\cJ}^{1/(Uh)}$ or $e^{1/(Uh)}$ there,
at the price of the factor $\exp(-\kappa/(4h))$. The
unweighted local sums are bounded as in \eqref{eq:Ucost},
allowing $\tau(V_{\cJ})$ on the first side. The additional
cost from the powers is bounded since
\begin{equation}\label{eq:rankin}
           \sum_{p\in\cJ}(e^{v_p/h}-1)\rho(p)/p\ll_P1
\end{equation}
by Chebyshev, using $v_p/h\le1$. The terms of total
degree at least two are summable uniformly for $Uh$
large, by comparison with $\sum_p p^{-3/2}$.
This proves the assertion.
\end{proof}

\section{Pairs with no prime to move}
\label{sec:residual}

Suppose now that $a$ has no prime in $(e^{\Lambda U},X^\sigma]$.
For given $m$ there are only $O_\sigma(1)$ choices for
the part of $a$ with primes above $X^\sigma$, since
$\log m\le3L$. We first estimate the total at all
remaining primes, with no restriction on $u_a$.

\subsect{Two short indices}
Extend $w_p$ by one for $T<v_p\le\Lambda$. With $Q(1)=1$,
define a multiplicative function $Q$ by the following rule
for $i\ge1$:
\[
 Q(p^i)=
   \begin{cases}
     0&v_p>\Lambda,\\
     A_i(p)&p\in\cJ,\\
     w_p/2&\text{otherwise}.
   \end{cases}
\]
The total cost at fixed $m$ is
\begin{equation}\label{eq:Q}
              \ll_\sigma\sum_{de\mid m}Q(d)Q(e).
\end{equation}
Indeed, for $p^j\Vert m$ with $v_p\le\Lambda$ outside
$\cJ$, the original cost is $1+jw_p$. The factor in
the sum is this plus $\binom j2(w_p/2)^2$. On $\cJ$
we have equality because $B_i(p)=\sum_{l=0}^i A_l(p)$.
Primes between $e^{\Lambda U}$ and $X^\sigma$ have
just one choice.

\begin{lem}\label{lem:cap}
A proportion bounded below of the sum in \eqref{eq:Q}
has $d,e\le X^{9/10}$. In the setting of \eqref{eq:tail},
if $\log m_{\cJ}>\kappa U$, a proportion bounded below
has both size bounds and
$\max(\log d_{\cJ},\log e_{\cJ})\ge\kappa U/12$.
\end{lem}
\begin{proof}
Normalize the weights to a probability law. The degrees
$(i,l)$ at each $p^j\Vert m$ have weights
$Q(p^i)Q(p^l)$ on $i+l\le j$ independently between
primes. Outside $\cJ$ the mean of either degree is at
most $j/3$, by interchanging that degree with $j-i-l$.
On $\cJ$ we claim the mean is at most $3j/8$. For
$j=1$ it is $z_p/(1+2z_p)$. For $j\ge2$ write $x=1-z_p$.
The denominator and the numerator of the mean are
\[
 D=\frac{(j+1)(j+2)}2-2xj+x^2,\qquad
 N=\frac{j(j+1)(j+2)}6-\frac{xj(j+1)}2+x^2 .
\]
The derivative of $3jD-8N$ in $x$ is
$-2j(j-2)+(6j-16)x$, nonpositive at both endpoints
of $[0,1]$. At one the polynomial itself is
$(j^3-9j^2+44j-48)/6$, positive at two and increasing
in $j$.

For the bounded number of primes with $j\log p>10^{-4}L$
and $v_p\le\Lambda$, require $i,l\le j/3$. Outside
$\cJ$ the probability for each is at least
\[
         \left(\frac{1+Q(p)\lfloor j/3\rfloor}{1+Q(p)j}\right)^2
                                                        \ge 1/25 .
\]
On $\cJ$ also require $i,l\ge j/5$. Here $j\to\infty$
uniformly by $U=o(L)$ and all weights in the indicated
square are one. This event also has probability bounded
below. On the other primes with $v_p\le\Lambda$, the
variance of each sum of logarithms is at most
$10^{-4}L\log m$ by independence. With probability at
least $9/10$, both sums are within $L/10$ of their means.
This gives
\[
          \max(\log d,\log e)\le\tfrac38\log m+L/10<0.9L
\]
on an event of probability bounded below.

For the extra assertion, if at least half the logarithm
of $m_{\cJ}$ is in the large powers above, then
$\log d_{\cJ}>\kappa U/10$ on the chosen event.
Otherwise the remaining powers on $\cJ$ have total
logarithm $H'>\kappa U/2$. At these primes the degrees
have the uniform law on $i+l\le j$. Their contribution
to $\log(de)$ is at most $H'$ and has mean $2H'/3$.
With probability at least $1/2$ it is at least $H'/3$.
Intersect with the variance bound and the independent
requirements on the large powers. The conclusion follows.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:all}]
Use \eqref{eq:rectangle} for the two bounded coefficients given
by Lemma~\ref{lem:cap}, with at most two tests for the
extra assertion. In the reference, extend the positive
sum to all sizes. The local factor is
\[
            \sum_{i,l\ge0} Q(p^i)Q(p^l)
                                \frac{\rho(p^{i+l})}{p^{i+l}}
                 =1+2Q(p)\frac{\rho(p)}p+O_P(p^{-2}).
\]
The primes with $T<v_p\le\Lambda$ cost a constant.
For the extra assertion insert the power $1/(Uh)$
of the appropriate part of $d$ or $e$ in the reference
and use \eqref{eq:rankin}. This proves the bounds in
the case under consideration. Lemma~\ref{lem:outside}
with $R=\Lambda$ covers the rest.
\end{proof}

In particular \eqref{eq:xi} and \eqref{eq:suppress}
hold on every compact interval of $u$. This includes
the changes of factors on a fixed band specified there.

\subsect{A bound depending only on the integer}
We return to \eqref{eq:positive}, with $0<\delta<T$
fixed. Take $w_p=0$ up to $v_p=\delta$ and $w_p=2$
from there to $T$, and take $\cJ=\varnothing$.
The weight is exactly
$\ind_{P^-(r)>e^{\delta U}}2^{|\omega_J(r)|}$.
When $a$ has no prime to move, \eqref{eq:Q} is bounded
up to a fixed factor by
\[
         \tau_3(m_0)=\sum_{de\mid m_0}1,\qquad
                  m_0=\prod_{\substack{p^j\Vert m\\
                                  \delta<v_p\le\Lambda}}p^j .
\]
We claim that $\tau_3(m_0)$ is uniformly integrable
in the limit under $A_m$. Write $Z_0$ for the sum with
$d,e\le X^{9/10}$. By Lemma~\ref{lem:cap} with $Q=1$
on this band and zero elsewhere on prime powers,
$\tau_3(m_0)\ll Z_0$. Positivity in the reference gives
\begin{equation}\label{eq:capmean}
          \limsup_X\sum_m A_m Z_0\le \exp(2\log(\Lambda/\delta)).
\end{equation}

On any fixed band in $(0,\infty)$ the prime list of $m$
itself under $A_m$ converges to the Poisson law with
intensity $\nuv$. Indeed, to compute joint factorial
moments in disjoint subintervals, test products of
a fixed number of distinct primes in \eqref{eq:rectangle}
with the other coefficient supported at one.
Each ordered multiplicity is bounded in terms of the
fixed order. The indices are $X^{o(1)}$, so the moments
converge by multiplicativity and \eqref{eq:primes}.
They determine the limit, for example by Bonferroni
bounds for the generating functions with parameters
in $[0,1]$. The same argument for $p^2$ excludes
squares on the band with error $o(1)$ in mass.

On lists of bounded sizes without squares,
$Z_0=3^{|\omega_{(\delta,\Lambda]}(m)|}$ for $X$ large.
The mean of this last power under the limiting law is
exactly the right side of \eqref{eq:capmean}. Subtracting
the contributions of these lists and then letting the
size bound grow proves the claim.

\subsect{Moving primes in the reverse direction}
We show that the contribution with no prime to move
is $o(1)$ with the indicated weight. Fix $R>\Lambda$
and let $J_1=(\Lambda,R]$. The mass of $m$ with no prime
on $J_1$ tends to $\Lambda/R$. By uniform integrability
on the \emph{fixed} band $(\delta,\Lambda]$, the cost of
these $m$ becomes arbitrarily small as $R$ increases.

For the other $m$, every prime on $J_1$ is in $r$ for
large $X$. At fixed $R$, require at most $N$ primes
on $(\delta,R]$ and omit squares there. By the same
uniform integrability, the loss tends to zero as
$X\to\infty$ followed by $N\to\infty$. Move all the
primes on $J_1$ from $r$ to $a$ and call the resulting
factors $r_0,a_0$. This is injective, since we recover
the whole list on $J_1$ from $a_0$. Also
\[
             u_{r_0}=-u-x_m+\sum_{v\in\omega_{J_1}(a_0)}v>\nu .
\]
The new coordinate ranges over a fixed compact subset of
$(\nu,\infty)$ at fixed $N,R$. Apply \eqref{eq:positive}
with initial absence in the first factor $r_0$ and with
the lists bounded in size. The weight on $(\delta,T]$
is unchanged. After translation for each fixed list,
the interval for $u_{r_0}$ has length $|I|$ and its
endpoints have zero mass. Hence we can omit $x_m$.
Dropping the bound on sizes in the limit but keeping
the absence on $J_1$ in $r_0$, the cost is at most
\[
        \frac{c_*}{\delta}|I|\,\frac{\Lambda}{R}
                                      \exp(\log(T/\delta)).
\]
Here the two bands are independent. Send $N$ and then
$R$ to infinity to obtain the assertion.

\subsect{A transfer rule}
We record the last step in a form that also applies to
signed limits. For any weights $D_m$ and any $F(a,r)$ put
\[
  \cL^*_{I,\delta}(D;F)
    =\sum_m D_m\!\sum_{\substack{ar=m,\,u_a\in I\\
                                      P^-(r)>e^{\delta U}}} F(a,r).
\]
We write $A$ in the first argument for the original
weights. By the positive law below we mean
\eqref{eq:positive}, including its restrictions to
any sublists.

\begin{lem}\label{lem:transfer}
Suppose $|D_m|$ is dominated by a sum of a fixed number
of nonnegative sequences satisfying \eqref{eq:rectangle}
and the size conditions on $m$. Let $|F_X|\le1$ and
suppose $F_X(a,r)=F_X(a/p,pr)$ whenever $p\mid a$,
$p\Vert m$ and $v_p$ is above a fixed bound.
Consider the measure on $u_a$ and any of the two lists
on $J=(\delta,T]$ given by $\cL^*_{I,\delta}(D;F_X)$.
We may keep either list, both or neither.

Assume that for compact $I\subset(\nu,\infty)$ this
measure agrees up to $o(1)$ with the positive law times
a bounded scalar $q_X$, also when both lists on any fixed
additional band $(\Lambda,R]$ with $\Lambda$ sufficiently
large are observed. Agreement here means convergence
of the difference against bounded tests continuous at
each set of list sizes. Then the conclusion for the
original observations holds on every compact interval $I$.
Tests bounded by a fixed multiple of $2^{|\omega_J(r)|}$
are allowed there.
\end{lem}
\begin{proof}
Take $\Lambda$ larger than all the bounds required.
By the preceding argument for each dominating sequence
and by \eqref{eq:outside}, up to a limiting cost
$O_{\delta,I_0,T,\Lambda}(1/R)$ we may assume the chosen
prime is in $J_1=(\Lambda,R]$. Move this prime
to $r'=pr$ as in Section~\ref{sec:exterior}. For fixed
$R$ the new position $u'=u+v_p$ is now in a compact
subset of $(\nu,\infty)$. A resulting pair can occur
at most $|\omega_{J_1}(r')|$ times. Even multiplied
by $2^{|\omega_J(r')|}$ this is at most
$2^{|\omega_{(\delta,R]}(r')|}$. Hence we can discard
squares and common primes on the latter band and pass
to the limit using the uniform integrability proved
in Section~\ref{sec:sieve}. For these simple primes
the weight is unchanged.

Distinguish a point $v$ of $\omega_{J_1}(r')$. In the first
list we require no point between $\Lambda$ and $v$, to
make the prime the smallest possible one. In the limiting
law this has probability $\Lambda/v$, independently
of the observed lists on $J$. Evaluate the test at
$u'-v$. Integrating over the distinguished point uses
the measure $dv/v$, with the rest of the list unchanged,
by canceling the factor for its choice against the
factorial in the Poisson series. This gives the desired
comparison times
\[
                \int_\Lambda^R\frac{\Lambda}v\frac{\dd v}v
                                             =1-\frac{\Lambda}R .
\]
All boundaries have zero limiting mass. Letting
$R\to\infty$ proves the result, including the assertion
on large lists by the same bounds.
\end{proof}

\begin{prop}\label{prop:every}
Equation \eqref{eq:positive} extends to every compact
interval of $u$. The assertion of uniform integrability
for the weight $2^{|\omega_J(r)|}$ on the rough quotients
and the negligible cost of squares and common primes
on $J$ also extend to these intervals.
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:transfer} with $D=A$, $F_X=1$
and $q_X=1$. The last assertions follow from the
same proof by restricting to the sets in question.
\end{proof}

\section{Large squares with and without multiplicity}
\label{sec:powers}

The signs on a pair need not agree with the sign on $m$.
A square in $r$ may annul $\mu(r)$ and a prime common
to $a,r$ may give $\mu(m)=0$ even when $\mu(a)\mu(r)\ne0$.
The positive law excludes such events in a fixed band.
We need the following further estimate.

\begin{prop}\label{prop:squares}
For any $y\to\infty$ put $E_y=\{m:\exists p>y,\ p^2\mid m\}$.
Then for every fixed $I,\delta,J$ as in Theorem~\ref{th:lists},
\begin{equation}\label{eq:squares}
  \sum_{m\in E_y}A_m+
       \cL^*_{I,\delta}(A;\ind_{E_y}(m)2^{|\omega_J(r)|})=o(1).
\end{equation}
In particular we can interchange $f(a)\mu(r)$ and $f(m)$
in these pair sums up to $o(1)$, even with an additional
factor bounded by $2^{|\omega_J(r)|}$ on the pairs
before inserting the signs.
\end{prop}
\begin{proof}
We may decrease $y$ to $\min(y,e^{\delta U})$.
For the first sum take the same independent fair signs
at primes $y<p\le Y_0$ in both coefficients in
\eqref{eq:rectangle}, zero elsewhere. On averaging,
the sum of incidences of $p^2\mid m$ is at most
$\sum_{p>y}\rho(p^2)/p^2+o(1)=o(1)$. For $p>Y_0$ we
have $m=p^2j$ with $j\le c_2 e^{2\nu U}$.
In particular $m$ has no prime with $2\nu+1<v_l\le B$
for any fixed $B>2\nu+1$ and large $X$.
The limiting mass is at most $(2\nu+1)/B$ by the law
of primes of $m$ following \eqref{eq:capmean}.
Let $B$ tend to infinity.

\subsect{Squares on pairs inside the rectangle}
First take $I\subset(\nu,\infty)$. We can omit the
power of two in \eqref{eq:squares} by uniform
integrability. At primes $y<p\le e^{\delta U}$ a square
must occur in $a$. Add the exclusion of those squares
to the requirement of initial absence in $r$ in
Proposition~\ref{prop:products}. In \eqref{eq:law},
conditional on $W_p=0$ the tail at $i$ of $V_p$ is
\begin{equation}\label{eq:conditional}
           Z_p(g(p^i)-g(p^{i+1}))=\rho(p^i)/p^i .
\end{equation}
Thus the added factor in the model is
$\prod_{y<p\le e^{\delta U}}(1-\rho(p^2)/p^2)=1+o(1)$.

For larger primes we can omit the initial absence in
the following estimates inside the test range.
First, a square in $a$ can be tested by its indicator
in the first coordinate, with the second index one.
The reference is at most
\begin{equation}\label{eq:sqcost}
           O_{P,I}(1+U)\sum_{p>e^{\delta U}}1/p^2=o(1).
\end{equation}
Indeed, for good primes $\rho(p^2 j)\le2\rho(j)$ and
the harmonic sum of $\rho(j)$ over any interval of
logarithms of length $O_I(U)$ costs $O_{P,I}(1+U)$ by
\eqref{eq:rho}. This includes intervals beginning below
zero in logarithmic coordinates. Second, if $p^2\mid r$
and $p^2\le Y_0$, take the interval indicator in the
first coordinate and the indicator of these prime
squares as second coefficient. This gives
\eqref{eq:sqcost} again.

For a common prime $p\le X^{1/4}$, move $p$ into $r$.
Now $a'=a/p$ and $p^2\mid r'=pr$. On $k<v_p\le k+1$
take $u_{a'}\in I+[k,k+1]$ with $a'\le Y_0$
as first condition and the prime squares of this
range as second. The first supports have bounded overlap
and the second are disjoint. Average signs in $k$
as in \eqref{eq:dyad}. This gives one error $o(1)$ and
the reference is bounded by \eqref{eq:sqcost}, even for
$U$ tending to infinity very slowly.

For a common prime $X^{1/4}<p\le Y_0$, take independent
fair signs $\epsilon_p$ as second coefficients on these
primes, zero elsewhere. In the first coordinate take
$\ind_{u_a\in I}\sum_{p\mid a}\epsilon_p$ on the same
prime range. There are at most four terms for each $a$.
After averaging, $p\mid a$ in the reference contributes
one factor $1/p$ and the second coordinate contributes
another. This gives \eqref{eq:sqcost}.

If $p^2\mid r$ with $p^2>Y_0$ or $p\mid r$ with $p>Y_0$,
the remaining part of $r$ after dividing by $p^2$ or $p$,
respectively, is at most $\exp((\nu+\sup I+1)U)$ for
large $X$. Choose $B_0>\max(\delta,\nu+\sup I+1)$.
There can be no prime of $r$ with $B_0<v_l\le B$ for
any fixed $B>B_0$ and large $X$. Restoring the initial
absence, \eqref{eq:positive} bounds the limiting mass by
$(c_*/\delta)|I|B_0/B$. Let $B\to\infty$.

\subsect{All pairs}
Apply Lemma~\ref{lem:transfer} with $F_X=\ind_{E_y}(m)$,
$D=A$ and $q_X=0$. All bounded additional observations
on interior pairs have limiting mass zero by the preceding
estimates. The condition on $m$ is unchanged by the
transfer. This proves \eqref{eq:squares}. With
$y=e^{\delta U}$, off $E_y$ the second factor is
squarefree and coprime to the first, which proves
the assertion on signs.
\end{proof}

For a fixed finite set of primes the mass of integers
avoiding their squares tends to the corresponding
finite product in \eqref{eq:squarefree} by
\eqref{eq:rectangle} and inclusion-exclusion.
The first assertion in \eqref{eq:squares} permits
passage to all primes. Indeed if the upper limit of
the mass for $p>y$ did not tend to zero with $y$,
one could choose a sequence $y\to\infty$ contradicting
that assertion. This proves \eqref{eq:squarefree},
including when some local factor vanishes.

\section{Observing all small prime powers}
\label{sec:profiles}

Define the probability law
\[
             \pi_p(i)=\frac{\rho(p^i)}{p^i}
                          -\frac{\rho(p^{i+1})}{p^{i+1}},\qquad i\ge0.
\]
Write $\pi_{\le y}$ for the law of the integer formed
with independent exponents of these laws at $p\le y$,
and no primes above $y$. We use total variation norm
equal to the sum of absolute masses on a countable set.

\begin{lem}\label{lem:global}
If $y\to\infty$ with $\log y=o(L)$, the measure of
$m_{\le y}$ under $A_m$ differs by $o(1)$ in total
variation from $\pi_{\le y}$.
\end{lem}
\begin{proof}
For $0\le b(s)\le1$ sum over $s\le X^{1/4}$ supported
on primes up to $y$, with the weight $b(s)$ and the
conditions $s\mid m$, $P^-(m/s)>y$. Use \eqref{eq:sieve}
for the absence condition. Its two divisibility
expansions have coefficients bounded by one and use
indices $d\le X^{o(1)}$ independent of $s$. In particular
the test is $sd\mid m$ even when $s,d$ have a common
prime. Thus \eqref{eq:rectangle} gives one error $o(1)$
for each bound. In the reference, divisibility by $sd$
has exactly the probability $\rho(sd)/(sd)$ under
$\pi_{\le y}$. Given divisibility by $s$, the probabilities
of the excluded events at good primes are at most $2/p$
or the conditioning event has zero probability. At
positive degree the conditional chance of one further
power is $1/p$ for a split good prime. Hence the sieve
has relative error $o(1)$ after positive summation,
as in Section~\ref{sec:sieve}.

Under $\pi_{\le y}$ the expected logarithm is
$O_P(1+\log y)$ by the local tails and Chebyshev's bound.
The mass lost to the restriction on $s$ therefore tends
to zero. Taking $b=1$ shows this also for $A_m$,
since their total tends to one. Uniformity in $b$
proves the lemma.
\end{proof}

\subsect{A local observation in the first factor}
Fix any $T_*>0$ and put $y_*=e^{T_*U}$. Let $\bX$ be
any real function on positive integers of modulus at
most one, allowed to depend on $X$. We shall prove
\begin{equation}\label{eq:localmean}
 \cL^*_{I,\delta}\big(A;f(m)\bX(a_{\le y_*})\big)
   =\frac{c_*|I|}{\delta}\sum_m A_m f(m)\bX(m_{\le y_*})+o(1)
\end{equation}
for $f=\lambda,\mu$ and also for $f=1$, with uniform
error in $\bX$. The point here is that $T_*$ can exceed
$\delta$. In this case the two arguments of $\bX$ can
differ on many of the pairs.

\begin{lem}\label{lem:unsigned}
Formula \eqref{eq:localmean} holds for $f=1$.
\end{lem}
\begin{proof}
Take $0\le\bX\le1$ by linearity, and first consider
a compact $I\subset(\nu,\infty)$. In addition to
$\bX(a_{\le y_*})$ and the initial absence in $r$,
observe the two lists on a band $(\Lambda,R]$ with
$\Lambda>\max(T_*,\delta)$. Take generating functions
with parameters in $[0,1]$ constant on subintervals
as for \eqref{eq:positive}.

Begin with $s=a_{\le y_*}\le X^{1/4}$. In the first
coefficient of \eqref{eq:rectangle} include the entire
weight on $a$, with this restriction. In the second
use the two sieve bounds for the exclusions on $r$.
This costs one error $o(1)$ for each bound, before
any expansion in $s$. In the reference at fixed $a$,
use the nonnegative upper polynomial in $r$ and the
nonnegative difference of upper and lower polynomials,
as in the proof of Proposition~\ref{prop:products}.
Only now sum over $s$ by requiring $s\mid a$ and
$P^-(a/s)>y_*$. Apply the appropriate upper and
lower bounds on $a/s$ to the latter exclusions and
to those on the disjoint band $(\Lambda,R]$. The
upper and lower expressions are justified by
\eqref{eq:given}.

If $e$ is the resulting index on $a/s$ and $d$ that
on $r$, \eqref{eq:harmonic} with $se,d$ has error
\[
                 \ll_P\frac{\tau(sed)^{C_P} L}{sed}X^{-1/25},
                   \qquad e,d\le X^{o(1)}.
\]
These errors sum to $o(1)$ even allowing the three
indices separately. In the probability law \eqref{eq:law},
condition on $V$ to undo the bounds in $r$. Next,
given $R_0$ and $s\mid V$, the probability of one more
power at any remaining good prime is at most $2/p$
by the ratio $w_{p,i+j+1}/w_{p,i+j}$, whenever the
conditioning has positive probability. We can therefore
remove the other sieve bounds with relative error
$o(1)$ in each of the positive estimates.

At $v_p\le\delta$, the conditional law of the exponent
in $a$ is $\pi_p$ by \eqref{eq:conditional}. At
$\delta<v_p\le T_*$, if this range occurs, the marginal
in $a$ differs by $O_P(p^{-2})$ in total variation
from $\pi_p$, by the first degree estimate
\eqref{eq:absence} and the sum over higher degrees.
The sum of these errors is $o(1)$. The upper band
$(\Lambda,R]$ gives the two independent lists of
\eqref{eq:positive} independently of these valuations.
As in Lemma~\ref{lem:global}, under the model the
restriction on $s$ omits mass $o(1)$ after including
the factor $c_PU|I|$ and the absence probability
$O(1/U)$. Taking $\bX=1$ and comparing with
\eqref{eq:positive} removes this restriction on the
original pairs as well.

By Lemma~\ref{lem:global} the resulting scalar relative
to the positive law is
$q_X=\sum_m A_m\bX(m_{\le y_*})$, up to $o(1)$.
The generating functions give this comparison for all
bounded continuous tests of the two upper lists by
the argument of \eqref{eq:positive}, taking subsequences
on which $q_X$ converges if necessary. Now use
Lemma~\ref{lem:transfer} with no other observations.
This proves the assertion.
\end{proof}

\subsect{An integrable product for the correction at a cutoff}
We record the bound needed when \eqref{eq:localmean}
is proved with signs. For $\xi\in\R$ put
\[
              M_\xi(m)=\prod_{\substack{p^j\Vert m\\p\le y_*}}
               (1+j g_p),\qquad g_p=\min(2,|\xi|v_p).
\]
Here $g_p$ denotes a frequency weight, distinct from
the divisibility probabilities $g(p^i)$.
\begin{lem}\label{lem:UI}
Uniformly in $\xi$,
\begin{equation}\label{eq:UI}
            \sum_m A_m M_\xi(m)\ll_{P,T_*}(1+|\xi|)^2+o(1).
\end{equation}
At each fixed frequency this product is uniformly
integrable in the limit under $A_m$. For
$|\xi|\le\xi_0=1/(1+T_*)$,
$M_\xi-1\le(|\xi|/\xi_0)(M_{\xi_0}-1)$ pointwise.
\end{lem}
\begin{proof}
Use \eqref{eq:Q} with $Q(p^i)=g_p/2$ for $p\le y_*$
and zero elsewhere, $i\ge1$. The sum $Z=\sum_{de\mid m}Q(d)Q(e)$
dominates $M_\xi$. By Lemma~\ref{lem:cap}, $Z\ll Z_0$
where $Z_0$ is its restriction to $d,e\le X^{9/10}$.
By \eqref{eq:rectangle}, the mean of $Z_0$ is at most
\[
        \prod_{p\le y_*}
         \left(1+g_p\rho(p)/p+O_P(p^{-2})\right)+o(1)
                           \ll_{P,T_*}(1+|\xi|)^2+o(1)
\]
as for \eqref{eq:xi}. At fixed $\xi$ the contribution
of degrees at least two at each fixed prime tends to
zero since $g_p\to0$, and these contributions are
uniformly summable. Thus the upper limit of the mean
of $Z_0$ is at most
\[
                   \exp\left(\int_0^{T_*}\min(2,|\xi|v)
                                                   \frac{\dd v}v\right),
\]
using \eqref{eq:primes} away from zero and Chebyshev's
bound near zero.

This is attained from below by counting in $Z_0$ only
primes with $v_p\in(\epsilon,T_*]$ on lists of bounded
sizes without squares there. For fixed bounds these
divisors are within the size limits. The local sum
at a simple prime is $1+g_p$. Hence the Poisson law
of the primes of $m$ gives the indicated limit on
increasing the size bound and then letting $\epsilon$
decrease to zero. This approximation from below by
bounded variables proves uniform integrability in the
limit. The last assertion follows by expanding the
product and using linearity of $g_p$ in $|\xi|$ on
the indicated interval.
\end{proof}

\section{A reference sequence with cancellation}
\label{sec:baseline}

The function $\bX(a_{\le y_*})$ may vary erratically with
$a$. Instead of estimating the signed reference directly
in each divisibility test, we will subtract a single
sequence of weights which has the right counts and whose
signed means vanish. The weights come from \cite[Section~3]{Near}.
We give the estimates needed here, including cancellation
after all small valuations have been observed.

\subsect{Weights on multiples}
Take as bad primes those dividing $2A(B^2-4AC)$. Put
\[
 b_p=\begin{cases}
     1-\rho(p)/p &p\text{ good},\\
     1 &p\text{ bad},
    \end{cases}
 \quad
 \mathcal W_p(i)=\frac{\rho(p^i)-\rho(p^{i+1})/p}{b_p},\qquad
 w(m)=\prod_p \mathcal W_p(\vomega_p(m)).
\]
In this section $\mathcal W_p(i)$ denotes a weight at a specified
degree. The entries are nonnegative by counting lifts.
The term at zero is one at good primes. It may vanish
at a bad prime, for example at $2$ for $n^2+n+2$.
At positive degrees at a good prime the weight is
$w_p^+=2(p-1)/(p-2)$ if $\chi(p)=1$, zero otherwise.
Telescoping gives
\[
          \sum_{i\ge j}\mathcal W_p(i)p^{-i}=\rho(p^j)/(b_p p^j).
\]

For some $\cm>0$, set
\[
          A_m^0=\frac{w(m)}{\cm X^2}\ind_{X^2<m\le2X^2}.
\]
We have for $k\le X^2$ in the first estimate and
$k\ge1$, $v\ge1$ in the second,
\begin{align}
 \sum_{m:\,k\mid m} A_m^0&=\frac{\rho(k)}k+
      O_P\left(\frac{w_*(k)}k(k/X^2)^{1/4}\right),\label{eq:base}\\
 \sum_{j\le v}w(kj)f(j)&\ll_P w_*(k)v\exp(-c\sqrt{\log(2v)}).
                                                        \label{eq:basef}
\end{align}
Here $w_*$ is nonnegative, $w_*(kl)\le w_*(k)w_*(l)$
and $\sum_{j\le v}w_*(j)\ll_P v$.

For completeness let $w_*(k)$ be the product over
good primes dividing $k$ of $w_p^+(1+C p^{-3/4})$
for a sufficiently large $C$. Its mean bound follows
by extracting $\mathcal Z=\zeta L(\cdot,\chi)$ as in
Lemma~\ref{lem:harmonic}. If $w_*(k)=0$ all multiples
have weight zero. Otherwise in the series in $j$
of $w(kj)$ or $w(kj)f(j)$ extract respectively
$\mathcal Z$ or $1/\mathcal Z$. In either case the
remaining coefficients have absolute sum with weights
$j^{-3/4}$ bounded by $O_P(w_*(k))$. At a good prime
not dividing $k$ the linear coefficients before
extraction differ from those of the extracted factors
by $O(1/p)$, and the higher terms cost $O(p^{-3/2})$
in this norm. For a good prime dividing $k$ take out
$w_p^+$ and use a local norm bound $1+O(p^{-3/4})$.
At bad primes all degrees have bounded weights, even
as the exponent in $k$ varies. We need no division by
a term of degree zero there.

The coefficients of $\mathcal Z$ have summatory function
$L(1,\chi)v+O_P(\sqrt v)$, and those of $1/\mathcal Z$
have sum $O_P(v\exp(-c\sqrt{\log(2v)}))$ by the hyperbola
method and the fixed-modulus estimates in
Section~\ref{sec:density}. Convolution gives
$\sum_{j\le v}w(kj)=\cm\rho(k)v+O_P(w_*(k)v^{3/4})$,
where $\cm$ is the positive residue at $k=1$.
Indeed the local residue ratio at $p^i\Vert k$ is
$\rho(p^i)$ by telescoping. This gives \eqref{eq:base}.
For \eqref{eq:basef} split the correcting factor at
$\sqrt v$ and apply the signed summatory bound below it.

In particular
\begin{equation}\label{eq:unit}
     \sum_{\substack{a,c\le X\\ j\le\log(X^2/(ac))<j+1}}
                  \frac{w_*(ac)}{ac}\ll_P 1+j\qquad(j\ge0),
\end{equation}
by dividing $\log(X/a),\log(X/c)$ into unit intervals.
Thus \eqref{eq:base} implies \eqref{eq:rectangle}
for $A_m^0$ even with absolute errors summed over
pairs, by summing $(1+j)e^{-j/4}$ from $2\nu U-1$
onwards. All positive conclusions of
Sections~\ref{sec:sieve}--\ref{sec:profiles} therefore
hold for $A^0$ as well. Enlarge the fixed support
interval $[c_1,c_2]$ to contain $[1,2]$ when using
both sequences together.

\subsect{A signed estimate with no small primes}
For integers supported on good primes let $w^+$ have
the factors $w_p^+$ at positive degrees and term one
at degree zero, omitting all bad primes. For $x,y\to\infty$
with $\log y=o(\log x)$, we claim that
\begin{equation}\label{eq:roughbase}
      \sum_{\substack{n\le x\\P^-(n)>y}}w^+(n) f(n)
                                   =o_P(x/\log y).
\end{equation}
The normalization matters when $\log x/\log y$ tends
to infinity slowly.

Put $D=\log x$ and $c(n)=w^+(n)\ind_{P^-(n)>y}$.
For fixed $s>0$ the Euler products give
\begin{equation}\label{eq:laplace}
   \frac{\log y}D\sum_n\frac{c(n)}{n^{1+s/D}}\longrightarrow
                   \frac{e^{-\eul}}s,\qquad
   \frac{\log y}D\sum_n\frac{c(n) f(n)}{n^{1+s/D}}\longrightarrow0 .
\end{equation}
Above $y$ one can use the Euler factors of $\mathcal Z$
and $1/\mathcal Z$, respectively, with relative errors
$1+O_P(1/y)$ in each product by the linear coefficients.
At primes up to $y$ the change from one to $1+s/D$
in the logarithm of the product costs $O_{P,s}((\log y)/D)$
by Chebyshev. The product for $\mathcal Z$ up to $y$
at one is asymptotic to $e^\eul L(1,\chi)\log y$
and $\mathcal Z(1+s/D)\sim L(1,\chi)D/s$.

Place masses $(\log y)c(n)/(D n^{1+1/D})$ at
$z=n^{-1/D}$ on $[0,1]$ and also form the measure
with the signs $f(n)$. By \eqref{eq:laplace} at
$s=1,2,\ldots$ and polynomial approximation, these
measures converge weakly to $e^{-\eul}\dd z$ and
zero, respectively. Domination by the positive measure
allows moving interval endpoints with limits of mass zero.
For $n\le x/y$ we have $z\ge e^{-1+o(1)}$, so we may
divide by $z$ and obtain
\begin{equation}\label{eq:signedharm}
         \sum_{n\le x/y}\frac{c(n)f(n)}n=o(D/\log y),\qquad
         \sum_{n\le x/y}\frac{c(n)}n=O_P(D/\log y).
\end{equation}

Since $c\le w_*$, replacing $D$ by $\log n$ in
$D\sum_{n\le x}c(n)f(n)$ costs $O_P(x)$ by partial
summation. Distinguishing a prime gives
\[
 D\sum_{n\le x}c(n) f(n)
       =-\sum_{d\le x/y}c(d)f(d)\sum_{y<p\le x/d}w_p^+\log p+O_P(x).
\]
Terms involving $p\mid d$ on the right, and additional
copies of a prime in the logarithm, cost
$O_P(x\sum_{p>y}(\log p)/p^2)$ by the same upper bound
on multiples and summation over powers. The inner sum
at upper endpoint $v\ge y$ is $v-y+o_P(v)$ uniformly
by the prime number theorem for fixed moduli. The term
in $y$ costs $O_P(x)$ and the rest gives $o(xD/\log y)$
by \eqref{eq:signedharm}. This proves \eqref{eq:roughbase}.

\begin{lem}\label{lem:baseline}
For $f=\lambda$ or $\mu$ and the functions of
\eqref{eq:localmean}, both
\begin{equation}\label{eq:basezero}
      \sum_m A_m^0 f(m)\bX(m_{\le y_*}),\qquad
      \cL^*_{I,\delta}(A^0; f(a)\mu(r)\bX(a_{\le y_*}))
\end{equation}
are $o(1)$ uniformly in $\bX$.
\end{lem}
\begin{proof}
For the first sum restrict to $s=m_{\le y_*}\le X^{1/4}$
by Lemma~\ref{lem:global}. Summing in $m/s$ by
\eqref{eq:roughbase} suffices since
$\sum_{P^+(s)\le y_*}w(s)/s\ll_P\log y_*$ by the Euler
product. All bad primes are already accounted for in $w(s)$,
including their factors at valuation zero.

For the second sum we can even include an arbitrary
bounded function of $r_{\le y_*}$. Increase $T_*$ if
necessary so $T_*>\delta$. Write $r=r_0 j$,
$r_0=r_{\le y_*}$. We may take $r_0$ squarefree with
a bounded number of primes, up to a cost arbitrarily
small in the limit by Proposition~\ref{prop:every}.
Then $r_0=X^{o(1)}$. We can use
$w(ar_0)w^+(j)$ in place of $w(ar_0j)$ at cost $o(1)$.
A difference requires a common prime $p>y_*$ of $a,j$.
The two weights there are each at most a constant
times $w_*(a/p)w_*(r/p)$ by the local factors.
Summing in $r/p$ and then $a/p$, the total cost is
$O_{P,I}((1+U)\sum_{p>y_*}1/p^2)$.

For fixed $a,r_0$ sum in $j$ by \eqref{eq:roughbase},
since $X^2/(ar_0)\ge X^{1-o(1)}$ and $P^-(j)>y_*$.
After division by $X^2$ the bound is $o(1/\log y_*)$
times
\[
       \sum_{u_a\in I}\frac{w_*(a)}a
       \sum_{\substack{p\mid r_0\ \Rightarrow\
                             e^{\delta U}<p\le y_*}}
                                      \frac{w_*(r_0)}{r_0}
           \ll_{P,I,\delta,T_*} 1+U .
\]
The inner sum is bounded by the Euler product for this
band of primes. Removing the fixed bound on the number
of primes proves the assertion.
\end{proof}

\section{A distribution with a variable number of distinguished primes}
\label{sec:marked}

For $f=\lambda$ or $\mu$ and $\bX,y_*$ as in
\eqref{eq:localmean}, write
\[
      \DQ=A_m-A_m^0,\qquad
           \sX(a)=f(a)\bX(a_{\le y_*}).
\]
Our tests give, by subtraction,
\begin{equation}\label{eq:center}
   \sup_{|\alpha|,|\beta|\le1}
      \ab{\sum_m\DQ\sum_{\substack{ac\mid m\\a,c\le Y_0}}
                           \alpha(a)\beta(c)}=o(1).
\end{equation}
All positive bounds apply to $|\DQ|$ by domination by
$A_m+A_m^0$. In particular the cost in positive limiting
measures is a factor of two.

In this section $u=u_a$ stays in $I_0\subset(\nu,\infty)$.
Fix a smooth function $\psi$ supported in the interior
of $I_0$. To distinguish a prime in $c$ we need a count
on $c$ in a test. We first impose a ceiling on that count,
pass to the limit at fixed ceiling, and then remove it.
For zero distinguished primes there is no ceiling.

Write $J'$ for a fixed compact interval in $(0,\infty)$.
For a continuous function $G$ supported in the interior of
$(J')^k$, let
\[
  Q_{G,N}(c)=\ind_{|\omega_{J'}(c)|\le N}
         \sum_{\boldsymbol v\subset\omega_{J'}(c)}^*G(\boldsymbol v)
\]
where the star denotes ordered selections of $k$ distinct
points. For $k=0$ take $J'$ empty and $Q=1$.
Given a smooth compactly supported test $\phi$ on $\R$,
we consider
\begin{equation}\label{eq:marked}
   \sum_m\DQ\sum_{abc=m}\sX(a)\mu(c)
                 \psi(u)\phi(t) Q_{G,N}(c).
\end{equation}
Use the coordinates \eqref{eq:coordinates}.

\subsect{Removing very small primes}
Take $T\ge1$ larger than the upper endpoint of the
support of $\phi$. Impose $P^+(b)\le e^{TU}$ before
Fourier inversion, where $P^+$ denotes the largest prime
factor with $P^+(1)=1$. We use
$\widehat\phi(\xi)=\int\phi(t)e^{-\ii\xi t}\dd t$.
At $r=bc$ fixed, each $p^j\Vert r$ with $v_p\le T$
and $v_p\notin J'$ gives
\[
                   e^{\ii\xi jv_p}-e^{\ii\xi(j-1)v_p}.
\]
Inside $J'$ there are at most two choices per prime,
and $|Q_{G,N}|\le\max(1,N)^k\norm G_\infty$.
Above $T$ there is at most one choice. Thus the
contribution with $P^-(r)\le e^{\delta U}$, for $\delta$
below $J'$ and $T$, is bounded in modulus by
\begin{equation}\label{eq:remove}
 C_{G,N,k,J',\psi,T,P}\!
   \int|\widehat\phi(\xi)|(1+|\xi|)^2
                  \min(1,\sqrt{|\xi|\delta})\dd\xi+o(1)
\end{equation}
by \eqref{eq:suppress}. Without that restriction we
have the same bound without the minimum by \eqref{eq:xi}.
The bounds hold with an extra factor of modulus at most
one depending on $a,r,\xi$, provided it is independent
of the split $r=bc$.
In particular $\phi(t)$ can be replaced in
\eqref{eq:marked} by $\phi(u+w)$ at cost $o(1)$.
Take $T$ large enough for both supports and use
$|e^{-\ii\xi x_m}-1|\ll|\xi|/U$ in the second bound.

\subsect{Signed limits}
Start with any sequence of $X$ tending to infinity.
After requiring $P^-(r)>e^{\delta U}$, take a subsequential
limit of the measures on both lists given by
$\cL^*_{I,\delta}(\Delta;\sX(a)\mu(r))$.
Take the upper end of the
band now to be $R>\max(T,\sup J')$. We can do this
simultaneously for all rational $\delta,R$ and compact
intervals of $u$ with rational endpoints in $(\nu,\infty)$.
Indeed on bounded list sizes one can order the points
and take a compact space by including the boundaries.
The positive measures dominate in total variation
on each set, and have negligible mass on large sizes.
Every limit is absolutely continuous with density of
modulus at most two relative to \eqref{eq:positive}.
The boundaries have zero limiting mass, so the limits
are compatible on increasing $\delta$ by requiring
additional absence and on decreasing $R$ by projection.
They extend to arbitrary fixed endpoints in the same
domains.

For now forget the list of $a$. Denote the signed limit
on $u$ and the remaining list $\omega=\omega_{(\delta,R]}(r)$
by $M_{\delta,R}$, with the interval for $u$ understood.
Thus
\begin{equation}\label{eq:Mlimit}
         |dM_{\delta,R}|
             \le\frac{2c_*}{\delta}\dd u\,d\Pi_{(\delta,R]}(\omega).
\end{equation}
In the absence of squares on the band we have
$\mu(c)=\mu(r)\mu(b)$ for the possible choices of $b$.
A square above the band makes both sides zero.
The exceptional squares on the band can be dropped
at fixed $N$ by the bound
$C_{G,N,k}2^{|\omega|}$ and uniform integrability.
With $s_B=\sum_{v\in B}v$ for a subset of a list,
the limit of \eqref{eq:marked} with the initial absence
is therefore
\begin{equation}\label{eq:alt}
 \int \psi(u)\sum_{B\subset\omega}(-1)^{|B|}\phi(s_B)
       \ind_{|(\omega\setminus B)\cap J'|\le N}
           \sum_{\boldsymbol v\subset\omega\setminus B}^{*}
                       G(\boldsymbol v)\ dM_{\delta,R}.
\end{equation}
Indeed, $B$ gives exactly the primes allocated to $b$.
Including a point above $T$ forces $\phi(s_B)=0$.
Discontinuities at the ends of the bands have limiting
measure zero.

\subsect{Removing the ceiling}
For a Poisson list of intensity $d\nuv$ on $(\delta,R]$,
\begin{equation}\label{eq:prodpois}
 \frac1\delta\E\prod_{v\in\omega\cap(\delta,T]}
                 \min(2,|\xi|v)
   =\frac1T\exp\left(\int_\delta^T\min(2,|\xi|v)\frac{\dd v}{v}\right)
   \ll \frac{(1+T|\xi|)^2}T .
\end{equation}
Use the series for the Poisson law and split the integral
at $2/|\xi|$ when this point is inside the range.

To remove the indicator in \eqref{eq:alt}, first keep
$B\subset(\delta,T]$ and invert $\phi$. Outside $J'$ the
alternating sum gives one factor $1-e^{\ii\xi v}$ for
each available point. In $J'$ the cost of the difference
is bounded by $\norm G_\infty 2^l l^k\ind_{l>N}$ with
$l=|\omega\cap J'|$. In the positive majorant
\eqref{eq:Mlimit}, this last count has a fixed Poisson
law independent of the remaining factors. Omitting $J'$
from the product in \eqref{eq:prodpois} increases the
bound by at most $e^{\nuv(J')}$. Hence the error tends
to zero with $N$ uniformly in small $\delta$. We have
only used a bound on $2^l l^k$ after passing to a Poisson
law.

\subsect{Uniformity in the number of primes}
In \eqref{eq:alt} without the indicator, first distinguish
the $k$ points and then choose $B$ from the others.
We use the multivariate Mecke formula
\cite[Theorem~4.4]{LP}. For a finite band, integrating
a sum over ordered distinct choices is the same as
integrating $k$ new points against $\nuv^{\otimes k}$
and adjoining them to an independent list of the
original law. Indeed the factor $1/l!$ at size $l$
in the Poisson series becomes $1/(l-k)!$.
Use this formula also for the density in
\eqref{eq:Mlimit}, evaluated on the enlarged list.
It is still bounded by two almost everywhere.
The alternating sum over the remaining list and
\eqref{eq:prodpois} now give the bound
\begin{equation}\label{eq:uniform}
     \frac{C_{P,\psi}}T
          \norm G_{L^1(\nuv^{\otimes k})}
        \int (1+T|\xi|)^2 |\widehat\phi(\xi)|\dd\xi .
\end{equation}
The constant is independent of $k,J'$.

On increasing $\delta$ to $\delta'$ below $J'$, the
difference requires at least one remaining point in
$(\delta,\delta']$. The gain in \eqref{eq:prodpois} is
\[
       1-\exp\left(-\int_\delta^{\delta'}
                  \min(2,|\xi|v)\frac{\dd v}v\right)
                              \le\min(1,|\xi|\delta').
\]
Thus there is a limit as $\delta\downarrow0$.
By duality in \eqref{eq:uniform} we can write it as
$\int G\,\cT_k(\phi)\dd\nuv^{\otimes k}$,
including a scalar when $k=0$. The functions
$\cT_k(\phi)$ are symmetric in their $k$ arguments.
Together they form a distribution in $t$ with values in
the Banach space
\begin{equation}\label{eq:space}
 E=\left\{(B_j)_{j\ge0}:B_j\in L^\infty_{\rm sym}(\nuv^{\otimes j}),
                       \quad \sup_j\norm{B_j}_\infty<\infty\right\}
\end{equation}
over $\CC$, with the supremum norm. Here a distribution
means a continuous linear map on the space of smooth
compactly supported tests. On any fixed compact set the
integral in \eqref{eq:uniform} is bounded by the supremum
norms of derivatives through order four, by integration
by parts.

At each fixed $N$, \eqref{eq:remove} and \eqref{eq:alt}
give a limit of \eqref{eq:marked} along the chosen
subsequence. Its limit as $N\to\infty$ is precisely
$\int G\,\cT_k(\phi)\dd\nuv^{\otimes k}$, by the uniform
cost of removing the ceiling in \eqref{eq:alt}.
In particular $\cT_0(\phi)$ is the direct subsequential
limit without any observations.

\subsect{Common support}
Take $K_1>\sup I_0+\nu$. We claim that
\begin{equation}\label{eq:supp}
                    \supp\cT\subset[0,K_1].
\end{equation}
Nonnegative support is immediate. Suppose $\phi$ is
supported in $(K_1,\infty)$. Replace $\phi(t)$ by
$\phi(u+w)$ in \eqref{eq:marked}. On this support
$u,w>\nu$ and we may insert the rectangle $a,c\le Y_0$.
For fixed $N$, Fourier inversion in $u+w$ separates
the coefficients on $a,c$ with bounded cost.
The coefficients include $\sX(a)$ on the first side
and $\mu(c)Q_{G,N}(c)$ on the second. Hence
\eqref{eq:center} gives $o(1)$. Taking $N\to\infty$
proves \eqref{eq:supp} for all the components at once.
This is the benefit of having removed the reference
sequence. No smoothness of $\bX$ is needed.

\subsect{The equation and a condition at large sizes}
For $g\in L^1(\nuv)$ write
\[
           (S_g B)_j(\boldsymbol v)
           =\int B_{j+1}(\boldsymbol v,v)g(v)\dd\nuv(v).
\]
Put $H(z)=\cT(e^{zt})$, defined by inserting a smooth
cutoff equal to one on a neighborhood of \eqref{eq:supp}.
We have
\begin{align}
  H'(z)&=-S_{v\mapsto v e^{zv}} H(z)\qquad(\Re z<0),\label{eq:ode}\\
 \lim_{R\to\infty} S_{\ind_{[1,R]}/\log R} H(0)&=H(0)
                  \quad\text{against each fixed component test}.
                                                        \label{eq:infty}
\end{align}
Here the tests are in $L^1(\nuv^{\otimes k})$ for each
fixed $k$.

For \eqref{eq:ode} multiply the summand in
\eqref{eq:alt}, without the ceiling, by $s_B$.
Distinguish a point $v$ of $B$ and delete it from $B$.
It is an additional distinguished point now outside
the chosen subset. The sign switches and the argument
of $\phi$ increases by $v$ relative to the smaller subset.
The logarithmic weight changes $d\nuv(v)$ into $dv$.
This gives
\begin{equation}\label{eq:move}
  \cT_k(t\phi)(\boldsymbol v)
    =-\int_0^T \cT_{k+1}(\phi(\cdot+v))(\boldsymbol v,v)\dd v.
\end{equation}
To justify this notation, work first with $\delta>0$
and by duality in the marked points. In Fourier
inversion each translate contributes the factor
$e^{\ii\xi v}$, which can be included in the test
on the extra mark. Thus \eqref{eq:uniform} applies
after integration against any such test, with its
$L^1$ norm taken also in the extra variable and with
the factor $v$ for the change of measure.
The part $v<\eps$
costs $O_\phi(\eps)$ by \eqref{eq:uniform} since translates
have the same Fourier majorant. On $[\eps,T]$ approximate
the family of translates and their first four derivatives
uniformly by families constant on subintervals. Then take
$\delta\downarrow0$ and use \eqref{eq:uniform} again.
This defines the displayed integral without evaluating
a function in $L^\infty$ on a prescribed null set.

Apply \eqref{eq:move} to $e^{zt}$ cut off above $T$
and unchanged on $[-1,T/2]$. For $\Re z<0$ let $T$
increase to infinity. On $v\le T/2-K_1-1$ the cutoff has
no effect by \eqref{eq:supp}. For the rest, insert a
fixed cutoff near $[0,K_1]$ in the translated test.
Its first four derivatives and the test itself are
$O_z(e^{v\Re z})$, taking the moving cutoffs with
uniformly bounded derivatives. The tail thus tends
to zero. This proves \eqref{eq:ode}.

For \eqref{eq:infty}, use any $\phi$ equal to one
near $[0,K_1]$ and fix a test $G$ on $k$ places as above.
Take $T_1>\max(T,\sup J',1)$ and add a distinguished
point in $[T_1,R]$. It cannot belong to $B$.
Averaging this insertion by dividing by $\log(R/T_1)$
and subtracting the original expression amounts to
inserting the factor
\[
                  \frac{|\omega\cap[T_1,R]|}{\log(R/T_1)}-1
\]
after the first $k$ points have been distinguished.
In the positive majorant \eqref{eq:Mlimit} the count is
independent of the factors in \eqref{eq:prodpois}.
Its Poisson variance gives the bound \eqref{eq:uniform}
with a further factor $1/\sqrt{\log(R/T_1)}$.
First take the limit in $\delta$. Then include $[1,T_1]$
by \eqref{eq:uniform}, divide the whole insertion by
$\log R$ instead of $\log(R/T_1)$ and let $R\to\infty$.
Density and the uniform bound give \eqref{eq:infty}.

\section{Rigidity of the equation for distinguished primes}
\label{sec:rigidity}

We prove the analytic statement separately. The compact
support in it must be common to all the components.
Write $E$ and $S_g$ as in Section~\ref{sec:marked}, with
$d\nuv(v)=dv/v$ on $(0,\infty)$. Symmetry gives
$S_f S_g=S_g S_f$ and $\norm{S_g}\le\norm{g}_1$.
Set
\[
           D(g)=\left(\int g\dd\nuv\right)1-S_g ,
\]
where $1$ denotes the identity operator.

\begin{thm}\label{th:rigid}
Let $\cT$ be an $E$-valued distribution supported in
$[0,K_1]$ for finite $K_1$ and put $H(z)=\cT(e^{zt})$.
Assume \eqref{eq:ode} and \eqref{eq:infty}.
There is a scalar $q$ such that
\[
                      \cT_j=q\delta'_0\qquad(j\ge0)
\]
as distributions, with constant values in the marked
variables. Thus $\cT_j(\phi)=-q\phi'(0)$.
\end{thm}

There is a related operator method for a continuous
sieve with a positive lower bound on the size of every
part. Feng \cite[Sections~2--3]{FengFloor} acts on lists
of variable length by commuting insertions, uses the
bounded support of completions and proves invertibility
at the origin by finite differences of characters.
Here insertions at arbitrarily small sizes are present.
The subtraction in $D$ will make the exponential converge
at the small end. We will need control of inverses along
the entire positive axis.

For example, the equation alone would allow a constant
$H$ with only the zeroth component nonzero. We use
\eqref{eq:infty} to prove that $H(0)=0$. Next, dividing
by $-z$ leads to an exponential of commuting operators.
Compact support first gives analytic continuation of
this exponential applied to just one vector. We need
an operator bound on a whole space to infer that each
averaged insertion acts as the identity.

\begin{proof}
\subsect{Removing the zero}
Integrate \eqref{eq:ode} from $-1$ to $-\eps$ on the
real axis. Replacing $H(x)$ by $H(0)$ in the integral
costs $O(1)$ in norm since $H(x)-H(0)=O(|x|)$ and
$\norm{v e^{xv}}_{L^1(\nuv)}=1/|x|$. Consequently
\[
                S_{e^{-\eps v}-e^{-v}}H(0)=O(1).
\]
The function in the subscript differs from
$\ind_{[1,1/\eps]}$ by $O(1)$ in $L^1(\nuv)$, as is
seen by splitting the integral at the two endpoints.
Divide by $\log(1/\eps)$ and apply \eqref{eq:infty}
to get $H(0)=0$.

Now $F(z)=H(z)/(-z)$ is entire. It is the transform
of an $E$-valued distribution $\cV$ supported in
$[0,K_1]$. Explicitly,
\[
            \cV(\phi)=-\cT\left(t\longmapsto
                                       \int_0^t\phi(s)\dd s\right).
\]
The right side is defined using any cutoff equal to one
near the support. We have $\cV'=\cT$, and the asserted
transform follows from $H(0)=0$. Using
$\int v e^{zv}\dd\nuv(v)=-1/z$ for $\Re z<0$ gives
\[
      F'(z)=D(v e^{zv}) F(z),\qquad
      F(z)=A(z)B,\qquad
      B=F(-1),\quad A(z)=\exp D(e^{zv}-e^{-v}).
\]
The difference in this exponential is integrable at
zero. Derivatives exist in norm on the left half-plane.
The formula for the solution follows by differentiating
$A(z)^{-1}F(z)$, since the operators commute.
If $B=0$ we are done.

\subsect{Continuation on the space generated by $B$}
Restrict to the closed linear span $E_0$ of all
$S_{g_1}\cdots S_{g_k}B$, including $B$ itself.
It is invariant under the insertions and their
operator exponentials. On the line $z=-1+\ii\tau$,
\begin{equation}\label{eq:vertical}
 \norm{A(z)}\le
   \exp\left(2\int_0^\infty e^{-v}
                 \min(2,|\tau|v)\frac{\dd v}{v}\right)
                      \ll (1+|\tau|)^4 .
\end{equation}
Define a distribution with values in bounded operators
on $E_0$ by the norm-convergent integral
\[
        \cM(\phi)=\frac1{2\pi}\int_\R
            \widehat{(e^t\phi)}(\tau) A(-1+\ii\tau)\dd\tau .
\]
Fourier inversion on the support of $\cV$ gives
$\cM(\phi)B=\cV(\phi)$. In detail, integrate the
Fourier inversion of $e^t\phi$ after multiplying by
$e^{-t}$ and a fixed smooth cutoff near $[0,K_1]$.
The convergence holds with any fixed number of
derivatives. Thus we can apply $\cV$ inside the integral.

If $\phi$ is supported off $[0,K_1]$, the operator
$\cM(\phi)$ kills $B$. It commutes with every $S_g$,
so it vanishes on the whole of $E_0$. Hence $\cM$
itself is supported in $[0,K_1]$. Its entire transform
continues $A$. Indeed, on the line in \eqref{eq:vertical}
this follows by uniqueness of the Fourier transform
of the tempered distribution $e^{-t}\cM$, and then
on the half-plane by analytic continuation. One can
apply any continuous linear functional on the space
of operators for these two steps.
The continuation itself is in operator norm. On the fixed
support, the exponential series for $e^{zt}$ with a smooth
cutoff converges locally uniformly in $z$ with all the
derivatives in $t$ needed for the defining integral.

Write $A$ for the continuation. On the positive real
axis it satisfies
\begin{equation}\label{eq:grow}
                  \norm{A(x)}\ll(1+x)^6 e^{(K_1+1)x}.
\end{equation}
Insert a smooth cutoff supported in $[-1,K_1+1]$ and
equal to one near $[0,K_1]$ in the definition of the
transform. Six integrations by parts in the Fourier
formula for $\cM$ suffice by \eqref{eq:vertical}.
The operators $A(z)$ and all their derivatives commute
with one another and the $S_g$, and $A(z)B=F(z)$
everywhere.

\subsect{Continuing a bound on inverses}
Call a bounded operator $C$ on $E_0$ accretive if
$\norm{\exp(-tC)}\le1$ for every $t\ge0$. This property
passes to norm limits, and to nonnegative linear
combinations of commuting operators with the property.
If $g\ge0$ is integrable, $D(g)$ is accretive by the
exponential series.

Take a bounded $f\ge0$ supported in
$[a,b]\subset(0,\infty)$ with $\int f\dd\nuv=1$.
Choose $c_0>0$ with $c_0 f\le1$. On the real interval
of invertibility of $A$ containing $-1$ consider
\[
         C(x)=A'(x)A(x)^{-1}-D(c_0 f(v)v e^{xv}).
\]
For $x<0$, all its derivatives, including order zero,
are accretive. Indeed they are
$D((1-c_0 f(v))v^{j+1}e^{xv})$ for $j\ge0$.
This holds all the way to the right end of the interval.
The simultaneous property is closed in the interval.
At any point with the property, Taylor's formula for
each derivative at a positive increment expresses it
as a norm limit of sums with nonnegative coefficients
of commuting accretive operators. A common disk of
analyticity works for all derivatives. This proves
the continuation assertion.

Since $A(-1)=1$, integration for $x\ge-1$ in this interval
gives
\begin{equation}\label{eq:inverse}
       A(x)^{-1}
        =\exp\left(-\int_{-1}^x C(y)\dd y\right)
              \exp\big(-D(c_0 f(v)(e^{xv}-e^{-v}))\big).
\end{equation}
This follows by differentiation, as inverses commute
with all the operators in the formula. Both factors are
contractions. In particular the interval extends to
$+\infty$. At a finite right endpoint the norm bound
one for $A(x)^{-1}$ and continuity of $A$ would give
invertibility there by the geometric series.

\subsect{Taking high differences}
In the second factor of \eqref{eq:inverse}, for $x\ge0$,
we can take out $\exp(-\lambda(1-S_f))$, where
$\lambda=c_0(e^{ax}-e^{-a})$. The remaining factor is
a commuting contraction by nonnegativity of the remaining
function in $D$. For any contraction $S$ and $s>0$ we have
\[
      \norm{(1-S)\exp(-s(1-S))}
        \le\sum_{j\ge0}\ab{1-j/s} e^{-s}\frac{s^j}{j!}
        \le s^{-1/2}.
\]
Subtract the shifted series and use the variance of
a Poisson random variable. Splitting $\lambda$ into
$k$ equal parts and applying \eqref{eq:inverse} gives
\[
        \norm{(1-S_f)^k}
          \le\norm{A(x)}(k/\lambda)^{k/2}.
\]
Take $k>2(K_1+1)/a$ and let $x\to\infty$ in
\eqref{eq:grow}. We find $(1-S_f)^k=0$.
Consequently $S_f^n$ is a polynomial in $n$ with
operator coefficients, by the binomial theorem.
Since it is bounded in norm, it is constant, and $S_f=1$.

Linearity and density now give
$S_g=(\int g\dd\nuv)1$ on $E_0$ for every $g\in L^1(\nuv)$.
It follows that $A(z)=1$ on this space and $F(z)=B$.
Moreover, applying products of the $S_g$ to $B$ and
reading the zeroth component shows that each $B_j$ is
almost everywhere the same constant $q=B_0$, by density
of tensor products in $L^1$. Thus $H(z)=-zB$. Uniqueness
of the Fourier transform gives the conclusion.
\end{proof}

\section{Recovering the signed law of the two lists}
\label{sec:inversion}

We continue on the subsequence chosen in
Section~\ref{sec:marked}. We first recover the list of
$r$ by undoing the alternating sum over its subsets.
Then moving one prime between $a$ and $r$ will determine
the joint law. By Theorem~\ref{th:rigid}, for each $\psi$
used above there is a number $q_\psi$ such that
\begin{equation}\label{eq:q}
                \cT_k(\phi)=-q_\psi\phi'(0)
                        \qquad(k\ge0).
\end{equation}

\begin{prop}\label{prop:inside}
On this subsequence there is $q\in[-2,2]$ such that
for every $\psi$ above, $q_\psi=q\int\psi$. The signed
measure $\cL^*_{I,\delta}(\Delta;\sX(a)\mu(r))$ on
$u_a$ and $\omega_{(\delta,R]}(r)$ converges to $q$
times the positive law, for every compact interval $I$
and $0<\delta<R$. In the interior $I\subset(\nu,\infty)$
we can also include the list of $a$ on
$(T_1,R]$ when $\max(T_*,\delta)<T_1<R$.
\end{prop}

\subsect{Multiplying by the product of differences}
Recall $M_{\delta,R}$ from \eqref{eq:Mlimit}. Form
\[
  dM^*_{\delta,R}=\prod_{v\in\omega}(1-e^{-v})\,dM_{\delta,R},
                 \qquad d\nuv_*(v)=(1-e^{-v})\dd\nuv(v).
\]
Writing $\Pi^*$ for the Poisson law with this intensity,
we have
\begin{equation}\label{eq:tilt}
    |dM^*_{\delta,R}|\le
           \frac{2c_*}{\delta}
             \exp\left(-\int_\delta^R e^{-v}\frac{\dd v}v\right)
                    \dd u\otimes d\Pi^*_{(\delta,R]} .
\end{equation}
This follows term by term in the Poisson series.
The scalar in \eqref{eq:tilt} tends to two as
$\delta\downarrow0$, $R\to\infty$, since
\begin{equation}\label{eq:gamma}
          \int_\delta^\infty e^{-v}\frac{\dd v}v
                         =-\log\delta-\eul+o(1).
\end{equation}
For instance integrate by parts and use
$\Gamma'(1)=-\eul$.

For continuous $G$ of compact support in $(0,\infty)^k$,
\begin{equation}\label{eq:factmom}
   \lim_{\delta\downarrow0,\,R\to\infty}
    \int\psi(u)\sum_{\boldsymbol v\subset\omega}^*
                    G(\boldsymbol v)\ dM^*_{\delta,R}
                      =q_\psi\int G\dd\nuv_*^{\otimes k}.
\end{equation}
Indeed, in \eqref{eq:alt} without the ceiling use
$G(\boldsymbol v)\prod_{i=1}^k(1-e^{-v_i})$ as the mark
test and take $\phi(t)=e^{-t}$ on $t\ge0$. For fixed
distinguished points the sum on the rest is
\[
           \sum_{B}(-1)^{|B|}e^{-s_B}
                        =\prod_{v\ \mathrm{remaining}}(1-e^{-v}).
\]
This gives precisely the integral in \eqref{eq:factmom}.

To justify the noncompact test, split a smooth extension
of $e^{-t}$ on $t\ge0$ into smooth pieces around integers
$n\ge0$ supported in $[n-1,n+1]$ with the first four
derivatives and the function itself $O(e^{-n})$.
For each piece in \eqref{eq:alt} one may restrict $B$
to points up to $\min(n+2,R)$. Use
\eqref{eq:prodpois} up to this same endpoint, for $R\ge2$,
and omit any distinguished points as in
\eqref{eq:uniform}. The result is
$O_{\psi,G}((n+2)e^{-n})$, uniformly in small $\delta$
and large $R$. For each fixed piece the original
construction of $\cT$ applies once $R$ exceeds both
the sizes of the marks and the upper end of the support.
This gives \eqref{eq:factmom} by \eqref{eq:q}.

The case $k=0$ gives $|q_\psi|\le2\int|\psi|$ by
\eqref{eq:tilt}. Thus $q_\psi=\int q(u)\psi(u)\dd u$
for some real $q(u)$ of modulus at most two, consistent
on overlapping intervals. On each compact band in
$(0,\infty)$ the signed measures in \eqref{eq:factmom}
converge to $q(u)\dd u\otimes\Pi^*$. To see this,
partition the band into intervals. Approximate their
indicators by continuous tests in \eqref{eq:factmom}
using \eqref{eq:tilt}. In the generating functions
of the counts expand around one using the factorial
moments. The positive bound \eqref{eq:tilt} gives uniform
exponential moments of all orders, so that one can
expand all the way to zero and recover every coefficient.
Subdividing the intervals proves the claim for lists.

\subsect{Undoing the product}
Fix $0<\delta_0<R_0'$ and require no point up to
$\delta_0$. Divide the measure in \eqref{eq:tilt}
on the left by
$\prod_{\delta_0<v\le R_1}(1-e^{-v})$, $R_1>R_0'$,
testing on $u$ and the list in $(\delta_0,R_0']$.
For fixed $R_1$ this operation is allowed in the limit
by the exponential moments on $[\delta_0,R_1]$.
To require absence down to zero, first omit points
below $\eps<\delta_0$. Their expected number is
$O(\eps)$ under the dominating Poisson law and they are
independent there of the inverse product.

Before taking the limit in $\delta,R$, with
$\delta<\delta_0$ and $R>R_1$, these operations recover
$M_{\delta_0,R_0'}$ up to the factor contributed by
points above $R_1$. For bounded tests the error is at
most a constant times
$\delta_0^{-1}\int_{R_1}^\infty e^{-v}\dd v/v$ by
\eqref{eq:Mlimit}, compatibility under restriction to
the initial absence and $1-\prod(1-t_i)\le\sum t_i$
for $0\le t_i\le1$. On the limiting Poisson law the
intensity on $(\delta_0,R_1]$ returns to $d\nuv$.
As $R_1\to\infty$ the scalar factor tends to
\[
   \exp\left(-\int_0^{\delta_0}(1-e^{-v})\frac{\dd v}v
                +\int_{\delta_0}^\infty e^{-v}\frac{\dd v}v\right)
                       =\frac{c_*}{\delta_0}
\]
by \eqref{eq:gamma}. Relabelling the endpoints, we have
proved
\begin{equation}\label{eq:marginal}
             dM_{\delta,R}=\frac{c_*}{\delta}
                         q(u)\dd u\otimes d\Pi_{(\delta,R]} .
\end{equation}

\subsect{The other list}
Fix $J=(\delta,R]$ and $J_+=(T_1,R]$ as in
Proposition~\ref{prop:inside}. In the interior, let
$D(u,\cA,\cR)$ denote the signed density relative to
the positive law on $u$ and the lists
$\cA=\omega_{J_+}(a)$, $\cR=\omega_J(r)$.
The list in the first factor stops short of the
primes covered by $\bX$. This leaves the coefficient
unchanged when we move a prime from that list.
By \eqref{eq:marginal},
\begin{equation}\label{eq:average}
              \int D(u,\cA,\cR)\dd\Pi_{J_+}(\cA)=q(u).
\end{equation}
We also have
\begin{equation}\label{eq:swap}
     D(u,\cA+\{v\},\cR)=D(u+v,\cA,\cR+\{v\})
\end{equation}
almost everywhere for
$du\otimes\Pi_{J_+}\otimes\Pi_J\otimes\nuv|_{J_+}$ on $u>\nu$.
In fact, for $p\Vert m$ and $p\mid a$,
$\sX(a)\mu(r)=\sX(a/p)\mu(pr)$ when $v_p\in J_+$. The initial
absence in $r$ is preserved. With $p$ distinguished we
have a bijection of pairs, translating $u$ to $u+v_p$.
First impose a fixed bound on the total size of the two
lists, invariant under such moves. The exceptions
involving squares or coincidences have negligible mass,
even counting the choices of the distinguished point.
Work on compact intervals in the first position and
their translates, all inside $(\nu,\infty)$. Pass to
the limit against continuous tests. Apply the Poisson
formula for one distinguished point on each side and
use translation invariance of $du$. This proves
\eqref{eq:swap} at bounded sizes and hence at all sizes.

Distinguish $k$ points in $\cA$ and apply \eqref{eq:swap}
successively. Using \eqref{eq:average} on the remaining
list shows that for almost all $u,\cR$,
\begin{equation}\label{eq:leftmom}
 \int D(u,\cA,\cR)\,|\cA|^{\underline{k}}\dd\Pi_{J_+}(\cA)
           =\int_{J_+^k} q(u+v_1+\cdots+v_k)\dd\nuv^{\otimes k},
\end{equation}
where $n^{\underline k}$ is the falling factorial.
The use of \eqref{eq:average} with $k$ points added
to $\cR$ is valid since adjoining points integrated
against $\nuv^{\otimes k}$ gives a measure absolutely
continuous with respect to $\Pi_J$, by the same
distinguished-point formula.

Multiply by $(-1)^k/k!$ and sum. Absolute convergence
after integration follows from the moment of $2^{|\cA|}$.
This gives
\begin{equation}\label{eq:empty}
  e^{-\nuv(J_+)}D(u,\varnothing,\cR)
    =\sum_{k\ge0}\frac{(-1)^k}{k!}
          \int_{J_+^k}q(u+v_1+\cdots+v_k)\dd\nuv^{\otimes k}.
\end{equation}
Thus $D(u,\varnothing,\cR)=C_{J_+}(u)$ is independent
of $\cR$ and $|C_{J_+}|\le2$. Moving all the points of
$\cA$ with \eqref{eq:swap} gives
\begin{equation}\label{eq:translate}
  D(u,\cA,\cR)=C_{J_+}\Big(u+\sum_{v\in\cA}v\Big),\qquad
  q(u)=\E_{\Pi_{J_+}} C_{J_+}\Big(u+\sum_{v\in\cA}v\Big).
\end{equation}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:inside}]
Keep $\delta,T_1$ fixed and take integers $R\to\infty$.
The law of the sum in \eqref{eq:translate} changes by
$o(1)$ in total variation under any bounded translation.
Indeed, the probability of no point on $[\sqrt R,R]$
is $R^{-1/2}$. Given the count there, if positive,
one summand is independent of the others with density
$2\ind_{[\sqrt R,R]}(v)/(v\log R)$, by taking a random
ordering. This density has variation
$O(1/(\sqrt R\log R))$. Integrating the difference of
its translates proves the assertion.

Compare \eqref{eq:translate} at two arguments $u,u'$
in any fixed compact interval, off the common null set
for these $R$. Since $|C_{J_+}|\le2$, we obtain
$q(u)=q(u')$. Thus $q(u)$ is a constant $q$ almost
everywhere. Now \eqref{eq:empty} gives $C_{J_+}=q$ for
every fixed band, and \eqref{eq:translate} gives $D=q$.
This includes the two lists on any higher fixed band
by increasing $R$ and projecting. Lemma~\ref{lem:transfer}
with $F_X(a,r)=\sX(a)\mu(r)$ now gives the conclusion
on the second list for arbitrary compact $I$.
\end{proof}

\section{The coefficient is the mean of the sign}
\label{sec:identify}

Continue along the subsequence of Proposition~\ref{prop:inside}.
Recall that $q$ is a scalar obtained by solving the system
of equations and recovering the lists.

\begin{lem}\label{lem:smooth}
For $h\in C^\infty_c(\R^2)$,
\begin{equation}\label{eq:smooth}
       \lim_X\sum_m \DQ\sum_{abc=m}\sX(a)\mu(c)h(u,w)
               =-q\int_\R\partial_2h(u,-u)\dd u .
\end{equation}
One may add separate shifts to $u,w$ depending on $m$
and tending uniformly to zero.
\end{lem}
\begin{proof}
First take $\psi(u)\phi(t)$ with both functions smooth
of compact support. We claim the limit is
$-q\phi'(0)\int\psi$. This is \eqref{eq:q} and
Proposition~\ref{prop:inside} for $\psi$ supported in
$(\nu,\infty)$. On any compact interval we still have
\eqref{eq:remove} with no primes distinguished, by
Proposition~\ref{prop:all}. Thus we may first impose
$P^-(r)>e^{\delta U}$. For fixed $\delta$ the alternating
sum in \eqref{eq:alt} now has the same limit on all
intervals, apart from the factor $\int\psi$, by
Proposition~\ref{prop:inside}. Indeed, squares at $v_p\le T$
are negligible in this calculation by
Proposition~\ref{prop:every} for the dominating sequences,
and squares at $v_p>T$ make the terms zero.
Letting $\delta$ decrease to zero proves the claim.

Write $H(u,t)=h(u,t-u)$ and use \eqref{eq:coordinates}.
We can replace $H(u,t-x_m)$ by $H(u,t)$ at cost $o(1)$,
also with the stated shifts. To see this, insert a fixed
smooth cutoff in $u$ equal to one on a neighborhood of
the required projection, and impose $P^+(b)\le e^{TU}$
for $T$ larger than all relevant $t$. Fourier inversion
in both variables permits the use of \eqref{eq:xi} in
the $t$ frequency. At fixed frequencies the change gives
a multiplier tending uniformly to zero, independent of
the choice of $b,c$ at fixed $a,r$. Rapid decay of
$\widehat H$ gives dominated convergence.
For $H(u,t)$ itself, expand in $u$ alone by Fourier
inversion, leaving the cutoff in place. Apply the
separated assertion to each frequency. The same bound
from \eqref{eq:xi} justifies integration, and gives
\eqref{eq:smooth} since $\partial_tH(u,0)=\partial_2h(u,-u)$.
\end{proof}

\subsect{Two independent cutoffs}
Use $R_i=Xe^{-s_iU}$ for $s_i\in(\nu+1,\nu+2)$, $i=1,2$.
Average independently with a smooth probability density
$\omega$ supported in this interval and put
$D(y)=\int_{-\infty}^y\omega(s)\dd s$.
We still have $\sX=\sX*\ind_{\NN}*\mu$ even though
$\sX$ need not be multiplicative. The part with
$a>R_1$ equals $\sX(m)$ since $m>R_1$.
Split it at $c=R_2$ and complete the part with
$c\le R_2$ in $a$. Averaging gives
\begin{align}
  \sX(m)={}&\sum_{abc=m}\sX(a)\mu(c)(1-D(u))(1-D(w))\notag\\
           &-\sum_{abc=m}\sX(a)\mu(c)D(u)D(w)+E_m,\qquad
              E_m=\sum_{abc=m}\sX(a)\mu(c)D(w).
                                                   \label{eq:two}
\end{align}

\begin{lem}\label{lem:correction}
We have $\sum_m|\DQ E_m|=o(1)$.
\end{lem}
\begin{proof}
Write $m=s m'$ with $s=m_{\le y_*}$, and write
$a=a_s a'$, $b=b_s b'$ and $c=c_s c'$ in the same way.
For given $c'\mid m'$ the large primes contribute
$(f*\ind_{\NN})(m'/c')\mu(c')$ after summing in $a',b'$.
This follows from
$\sX(a)=\sX(a_s)f(a')$ by coprimality.
There is at most one nonzero choice of $c'$.
Indeed $c'$ must be squarefree and $m'/c'$ must be a
square for $f=\lambda$, or one for $f=\mu$.

Outside the event
\begin{equation}\label{eq:exception}
        s>X^{1/4}\qquad\text{or}\qquad
                    p^2\mid m\text{ for some }p>y_*
\end{equation}
we have $c'=m'\ge c_1 X^{7/4}$, and then $D(w)=0$
for large $X$. By Lemma~\ref{lem:global} and
Proposition~\ref{prop:squares}, the event has mass
$o(1)$ under $A+A^0$. We still have to bound the
correction on it.

Write $w'=u_{c'}$. Replacing $D(w'-\log c_s/U)$ by
$D(w')$ gives on the small primes just $\sX(s)D(w')$,
by the same convolution identity. In the difference,
Fourier inversion for $\omega$ followed by integration
over the shift gives a multiplier
\[
           \frac{\exp(-\ii\xi\log c_s/U)-1}{\ii\xi}.
\]
For a given $a_s\mid s$ the sum of the numerator
weighted by $\mu(c_s)$ over $c_s\mid s/a_s$ vanishes
if $a_s=s$. Otherwise the constant term sums to zero,
leaving $\prod_{p\mid s/a_s}(1-e^{-\ii\xi v_p})$.
Summing the absolute bounds over $a_s$ gives
\begin{equation}\label{eq:diffprod}
        |E_m|\le 1+\frac1{2\pi}\int_\R
              \frac{|\widehat\omega(\xi)|}{|\xi|}(M_\xi(m)-1)\dd\xi .
\end{equation}
Indeed, at $p^j\Vert s$ there are $j$ ways to leave
a positive degree in $s/a_s$, and one to leave none.
For each fixed frequency Lemma~\ref{lem:UI} gives
a negligible integral of the product on
\eqref{eq:exception} under either sequence. Its last
inequality absorbs the division by $|\xi|$ near zero.
Away from zero use \eqref{eq:UI} and rapid decay.
Dominated convergence proves the assertion.
\end{proof}

\begin{proof}[Proof of \eqref{eq:localmean} and Theorem~\ref{th:rough}]
Take the mean of \eqref{eq:two} with weights $\DQ$.
The sum with $D(u)D(w)$ is $o(1)$ by \eqref{eq:center}
since its two coefficients are supported in the rectangle.
Lemma~\ref{lem:correction} handles the last term.

The first weight in \eqref{eq:two} is effectively compact.
Both arguments are at most $\nu+2$, and $u+w\ge-O(1/U)$.
Multiply it by a smooth cutoff equal to one on
$[-\nu-3,\nu+3]^2$ of slightly larger compact support.
The derivative of the cutoff does not contribute on the
line $w=-u$. By \eqref{eq:smooth} we obtain
\[
         \lim_X\sum_m\DQ\sX(m)
               = q\int_\R(1-D(u))\omega(-u)\dd u=q .
\]
Proposition~\ref{prop:inside} now gives the comparison
for the difference of the weights. By Lemma~\ref{lem:baseline}
we can restore the reference on both sides. By
Proposition~\ref{prop:squares} we can replace $f(a)\mu(r)$
by $f(m)$. This proves \eqref{eq:localmean} for both signs.
The case without signs is Lemma~\ref{lem:unsigned}.
The extraction was possible along every sequence, for
arbitrary choices of $\bX$, giving the asserted uniformity.
Taking $\bX=1$ proves Theorem~\ref{th:rough}.
\end{proof}

\begin{cor}\label{cor:smooth}
For $h\in C^\infty_c(\R^2)$ we have
\[
   \sum_m A_m\sum_{abc=m}f(a)\mu(c)h(u,w)
                =-B_f\int_\R\partial_2h(u,-u)\dd u+o(1).
\]
\end{cor}
\begin{proof}
Take $\bX=1$ in \eqref{eq:smooth} and use the identification
of $q$ above. The contribution with $A_m^0$ is $o(1)$
by \eqref{eq:basef}. Indeed, fix $k=bc$ and sum in $a$
with $a\ge X^{1-o(1)}$, using partial summation for the
smooth weight and restricting to $X^2<ka\le2X^2$.
The exponential saving absorbs
$\sum_{b,c\le2X^2}w_*(bc)/(bc)\ll_P L^2$.
This proves the conclusion along each extracted
subsequence, as required.
\end{proof}

\section{Adding a list of independent primes}
\label{sec:exchange}

We prove Theorem~\ref{th:lists}. The coefficient
in \eqref{eq:localmean} depends on the small part of $a$.
We now need tests on two small parts, which may depend
on the identities of the primes jointly. We begin by
moving all the primes of the band from $r$ into $a$.

\subsect{Two evaluations of the same sum}
Use the notation of Theorem~\ref{th:lists}. Write
$s=m_-$ and $t=m_J$ in this section. First take $\sigma=1$ or $\lambda$ and write $G_X$ for
a test on $(s,d,j)$ alone with
$|G_X(s,d,j)|\le 2^{\omega(j)}$. The comparison
\eqref{eq:localmean} applies also to complex tests by
linearity in their real and imaginary parts. We claim
\begin{equation}\label{eq:allmove}
 \cL^*_{I,\delta}\left(A;\sigma(m)G_X(s,a_J,r_J)\right)
      =\frac{c_* |I|}T\sum_m A_m\sigma(m)
                     \sum_{j\mid t}G_X(s,t/j,j)+o(1).
\end{equation}
In fact, to each pair assign $j=r_J$, $a'=aj$, $r'=r/j$.
Then $P^-(r')>e^{TU}$ and $a'_{\le e^{TU}}=st$.
Conversely one can choose any divisor $j\mid t$ given
the new pair. It recovers exactly one original pair
under the sole restriction $u_{a'}\in I-\log j/U$.

To apply this observation restrict $t$ to squarefree
integers with $\omega(t)\le K$ for fixed $K$. On the
left the loss is negligible as $X\to\infty$ followed by
$K\to\infty$, by Propositions~\ref{prop:every}
and~\ref{prop:squares}. On the right use
\begin{equation}\label{eq:tau}
              \sum_{j\mid t}2^{\omega(j)}
               =\prod_{p^i\Vert t}(1+2i)\le\tau_3(t).
\end{equation}
This is uniformly integrable under $A_m$ as proved
after \eqref{eq:capmean}.

At fixed $K$ the shifts $\log j/U$ are in $[0,KT]$.
Round each to a grid of mesh $\epsilon$. For each
grid point the sum of the weights assigned to it
is a function of $st$ of modulus at most $3^K$.
Thus we can apply \eqref{eq:localmean} to the translated
interval with roughness parameter $T$ and $T_*=T$.
For the errors at each grid point take the two boundary
intervals of length $O(\epsilon)$ and use the unsigned
comparison for the absolute weights assigned to that
point. Their sum over the grid at fixed $st$ is at
most $3^K$, so the total limiting error is
$O_K(\epsilon)$. Let $\epsilon$ decrease to zero and
then let $K$ tend to infinity. Translation preserves
the interval length, proving \eqref{eq:allmove}.

Take $|I|>0$ and put $G_X(s,d,j)=b(sd)$ for an arbitrary
$|b|\le1$. The left hand side of \eqref{eq:allmove}
can also be evaluated directly by \eqref{eq:localmean}
at roughness parameter $\delta$ with $T_*=T$.
We obtain
\begin{equation}\label{eq:add}
          \sum_m A_m \sigma(m)\sum_{j\mid t} b(st/j)
             =\frac T\delta\sum_m A_m\sigma(m)b(st)+o(1).
\end{equation}
The test $b(st)$ is arbitrary on $(s,t)$, since their
prime supports are disjoint.

\subsect{An equation on a discrete probability space}
Let $\nu_0=\pi_{\le e^{\delta U}}$ and let $\Pi$ be
the law of the integer $N$ of Theorem~\ref{th:lists}.
Both laws vary with $X$. By Lemma~\ref{lem:global},
the positive law of $(s,t)$ is within $o(1)$ in total
variation of $\nu_0\otimes\Pi$. Indeed on the band
$\pi_p$ differs from the Poisson law by $O_P(p^{-2})$
in total variation, by comparison at degrees zero
and one and summation of the remaining terms.

Let $F(s,t)$ be the conditional mean of $\sigma(m)$
under $A_m$ given $(s,t)$, zero on pairs of zero mass.
Hence $|F|\le1$. In \eqref{eq:add} we may replace the
signed law on $(s,t)$ by $F\dd\nu_0\dd\Pi$ up to $o(1)$.
This follows by total variation for bounded weights
and then by truncation, using \eqref{eq:tau}. Under
$\Pi$ we have $\tau_3(t)\le3^{\Omega(t)}$, where
$\Omega(t)$ is Poisson of bounded mean
\[
                  M=\sum_{v_p\in J}\rho(p)/p
                        =\log(T/\delta)+o(1).
\]
In this model we may count a divisor as a choice of
a subset of individually labeled occurrences. Only
integers with a square can change their count. Their
probability tends to zero and $2^{\Omega(t)}$ has
bounded second moment.

With labeled occurrences the Poisson series gives,
for fixed $s$,
\begin{equation}\label{eq:labeled}
 \E F(s,N)\sum_{\text{choices }j} b(sN/j)
             =e^M\E F(s,N_1 N_2)b(sN_1).
\end{equation}
At each prime the label count gives
$\binom{i+l}{i}/(i+l)!=1/(i!l!)$. The factor $e^M$
accounts for the second normalization. By \eqref{eq:add},
$e^M=T/\delta+o(1)$ and the freedom in $b$, this yields
\begin{equation}\label{eq:addone}
     \norm{F-KF}_{L^1(\nu_0\otimes\Pi)}=o(1),\qquad
                   KF(s,t)=\E F(s,tN).
\end{equation}
The law after the addition has twice the original
intensity, so this estimate needs justification
before it can be iterated.

\subsect{Symmetrizing the added lists}
For fixed integer $k\ge1$ we have
$\norm{F-K^kF}_1=o(1)$ for the same measure.
Indeed for $0\le i<k$ the product of $i+1$ independent
integers of law $\Pi$ has density
$e^{-iM}(i+1)^{\Omega(t)}$ relative to $\Pi$.
Its $L^2$ norm is $\exp(i^2 M/2)$, bounded at fixed $i$.
Since $|F-KF|\le2$, \eqref{eq:addone} gives convergence
to zero also in $L^2$. Apply Cauchy's inequality to
the integral of $K^i|F-KF|$ and sum over $0\le i<k$.

Put $\bar F(s)=\E F(s,N)$. For any $|b(s,t)|\le1$ let
$b_0(s,t)=b(s,t)-\E b(s,N)$. The centering must be
done separately at each $s$, since the tests on the
different lists share that argument. Take $s$ of law $\nu_0$ independently of $k+1$ copies
$N_i$ of $N$. By iteration and then exchangeability,
\begin{align*}
      \int (F-\bar F)b\dd\nu_0\dd\Pi
             &=\int F b_0\dd\nu_0\dd\Pi\\
             &=\E F(s,N_1\cdots N_{k+1})b_0(s,N_1)+o_k(1)\\
             &=\E F(s,N_1\cdots N_{k+1})
                       \frac1{k+1}\sum_{i=1}^{k+1}b_0(s,N_i)+o_k(1).
\end{align*}
At fixed $s$ the average of $b_0$ has $L^2$ norm at most
$1/\sqrt{k+1}$ by independence and centering.
Take the supremum in $b$, then let $X\to\infty$ and
finally $k\to\infty$. We have shown
\begin{equation}\label{eq:indep}
                       \norm{F-\bar F}_1=o(1).
\end{equation}
The bound from symmetry is independent of the number
of primes on the band.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:lists}]
By marginalization $\bar F\dd\nu_0$ is within $o(1)$
in total variation of the measure on $s$ weighted
by $\sigma(m)$. Thus \eqref{eq:indep} gives
\eqref{eq:single} with $\lambda(m)$ observed,
by the two choices of $\sigma$ and linearity.
Except on the event in \eqref{eq:squares} with
$y=e^{\delta U}$ we have $\mu(m)=\lambda(m)\mu^2(s)$.
This gives the assertion with both signs.

In \eqref{eq:allmove} replace the law of $(s,t)$ weighted
by $\sigma$ by the product of its first marginal and
$\Pi$, using \eqref{eq:tau} and uniform integrability
again. Count divisors of $N$ by labeled occurrences as
in \eqref{eq:labeled}. The error on squares is negligible
even with the majorant $3^{\Omega(N)}$. The resulting
sum over choices has expectation
$e^M\E G_X(s,N_1,N_2)$, giving the factor
$c_*|I|/\delta$ in place of $c_*|I|/T$ up to $o(1)$.
The same separation by signs now works by
\eqref{eq:squares} on pairs and the bounded expectation
of the majorant on the right. This proves \eqref{eq:lists}.
\end{proof}

\section{A derivative jump on the diagonal}
\label{sec:diagonal}

We now take the same cutoff in both variables. After
integration in its position, the weight is a smooth
function of $\max(u,w)$. The jump in the first
derivative across $u=w$ gives quadratic decay of
the Fourier transform in the normal direction.
The exponent two in \eqref{eq:xi} is too large
to use this decay. We will obtain an exponent below
one in that direction.

\begin{prop}\label{prop:frequency}
Let $\psi\in C^\infty_c(\R)$, $T\ge1$ fixed and
$|\kappa_m|\le1$. For real $\eta,\xi$, set
\begin{equation}\label{eq:frequency}
 \cS(\eta,\xi)=\sum_m A_m\kappa_m
       \sum_{\substack{abc=m\\P^+(b)\le e^{TU}}}
       f(a)\mu(c)\psi(u)
                e^{\ii\eta(u+w)+\ii\xi(u-w)}.
\end{equation}
For each $\eps>0$ and some absolute $C$,
\begin{equation}\label{eq:sublinear}
   |\cS(\eta,\xi)|\ll_\eps
          (1+|\eta|)^C(1+|\xi|)^{2/\pi+\eps}+o(1),
\end{equation}
where the implied constant can depend on the fixed data.
The bound is uniform even if $\kappa_m$ depends on
both frequencies.
\end{prop}

We prove the proposition in Section~\ref{sec:three}.
Here is the calculation explaining the exponent.
For a prime occurring just once in $m$, the three
choices of $a,b,c$ give a local sum with main part
$1-2\cos(\xi v_p)$. We can use
\[
        |1-2\cos x|\le 1+2(-\cos x)_+,\qquad
          \frac1{2\pi}\int_0^{2\pi}2(-\cos x)_+\dd x
                                             =\frac2\pi .
\]
The term one will be absorbed when removing the cost
of the range of $u$. This leaves precisely the second
term to estimate on a suitable range of primes.

\begin{cor}\label{cor:kink}
Suppose $h$ is continuous of compact support on the
plane and smooth up to the boundary on each side
of $u=w$. Then, for $\gamma_m,\gamma'_m=o(1)$ uniformly,
\begin{equation}\label{eq:kink}
 \sum_m A_m\sum_{abc=m}f(a)\mu(c)h(u+\gamma_m,w+\gamma'_m)
            =-B_f\int_\R\partial_2h(u,-u)\dd u+o(1).
\end{equation}
The value of the integrand at $u=0$ may be omitted.
\end{cor}
\begin{proof}
Put $h_1(s,d)=h((s+d)/2,(s-d)/2)$. For every $M>0$,
\[
           |\widehat h_1(\eta,\xi)|
                \ll_{h,M}(1+|\eta|)^{-M}(1+|\xi|)^{-2}.
\]
Indeed all tangential derivatives are continuous and
their second derivatives in $d$ are finite measures,
by integration by parts on the two halves. Choose
$\psi$ equal to one near the first projection of the
support and $T$ large enough to have $t<T$ throughout
a neighborhood of that support. Thus we can impose both
cutoffs in \eqref{eq:frequency} before Fourier inversion.
At fixed frequencies the difference caused by the shifts
is a multiplier
\[
       e^{\ii\eta(\gamma_m+\gamma'_m)+\ii\xi(\gamma_m-\gamma'_m)}-1
\]
tending uniformly to zero. Apply \eqref{eq:sublinear}
by homogeneity, taking $\eps$ small enough to have
$2/\pi+\eps<1$. Dominated convergence gives $o(1)$
for the difference.

Convolve $h$ with a smooth compactly supported approximate
identity. The same cutoffs work for all small widths.
The Fourier bounds just used control the error uniformly
as the width tends to zero, since the multiplier tends
to one at each frequency. For fixed width apply
Corollary~\ref{cor:smooth}. The derivatives
of the smooth approximations are uniformly bounded
by the Lipschitz bound and converge at $(u,-u)$ for
$u\ne0$. Letting the width tend to zero proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:overlap}]
Put $D(y)=\int_y^\infty\omega(s)\dd s$. With the fixed
threshold $Xe^{-sU}$, the weight is $D(\max(u,w))$.
With the threshold $\sqrt m\,e^{-sU}$ we add $x_m/2$
to both arguments. On $u+w\ge-O(1/U)$ both weights have
bounded support in the plane, uniformly for large $X$.
Apply \eqref{eq:kink} with a smooth compact cutoff
equal to one on a neighborhood of that region of support.
On $w=-u$ the partial derivative with respect to $w$ is
$-\omega(-u)$ for $u<0$ and zero for $u>0$.
This gives \eqref{eq:overlap}.
\end{proof}

\section{The three places for a prime}
\label{sec:three}

\begin{proof}[Proof of Proposition~\ref{prop:frequency}]
Fix a compact interval $I$ containing the support of
$\psi$. At fixed $a$, on summing over $bc=r$, each
prime $p\mid r$ with $v_p\le T$ costs at most
\begin{equation}\label{eq:ordinaryw}
                     w_p=\min(2,|\eta-\xi|v_p).
\end{equation}
This is the difference of the phases from putting
either zero or one copy in $c$. For $v_p>T$ at most
one choice contributes. Thus \eqref{eq:xi} suffices
when $1+|\xi|$ is bounded, and \eqref{eq:all} with all
$w_p=2$ gives $O(U^2)+o(1)$ for all frequencies.
This suffices for $1+|\xi|>U^5$.

On the remaining range take
\begin{equation}\label{eq:band}
 F=\min(1+|\xi|,U)\ge F_0,\qquad
 h=(\log F)^{-2},\qquad \cJ=\{p:1/F<v_p\le h\}
\end{equation}
with $F_0$ sufficiently large. Then $hU\to\infty$
uniformly. Fix $\kappa>0$ and let $I^+$ enlarge $I$
by $\kappa$ at each end.

\subsect{Summing all assignments in the band}
First require $\log m_{\cJ}\le\kappa U$. At fixed $m$
and fixed part of $a$ outside $\cJ$, retain the group
of assignments on $\cJ$ if some assignment gives
$u\in I$. All assignments in this group then give
$u\in I^+$. Expand $\psi(u)$ by Fourier inversion at
frequency $\tau$. The sum over each retained group now
factors at the primes. Outside $\cJ$ the estimate
\eqref{eq:ordinaryw} remains valid. At $p^j\Vert m$
on $\cJ$, write
\[
 Z=e^{-\ii(\eta+\xi+\tau)v_p},\qquad
 Y'=e^{-\ii(\eta-\xi)v_p},\qquad
 L_j=\sum_{i+l\le j}f(p^i)\mu(p^l)Z^i(Y')^l .
\]
Then $L_1=1-Z-Y'$ and $|L_j-L_{j-1}|\le2$ for $j\ge2$.
Put
\[
 q_p=\min(3,1+2(-\cos(\xi v_p))_++(2|\eta|+|\tau|)v_p),
                         \qquad z_p=(q_p-1)/2.
\]
We have $|L_1|\le q_p$. With \eqref{eq:special}, suppressing
the argument $p$, put
\[
              C_j=\sum_{i=0}^j A_iB_{j-i}
                         =\sum_{i+l\le j}A_i A_l .
\]
Then $C_1=q_p$ and $C_j-C_{j-1}\ge2$ for $j\ge2$ by
the two terms with one degree zero. Hence $|L_j|\le C_j$
for every $j$.

Expanding $C_j$ divides the prime power once again
between $a$ and $r$. We can drop the group condition and
the restriction on $m_{\cJ}$, retaining $u\in I^+$ for
every resulting term. Thus a bound before integration
against $|\widehat\psi(\tau)|/(2\pi)$ is
$\cL_{I^+}(A'B')$ with \eqref{eq:ordinaryw} off $\cJ$
and \eqref{eq:special} on $\cJ$. By Proposition~\ref{prop:all}
it is $O(H)+o(1)$ with
\begin{equation}\label{eq:angle}
 \log H=\sum_{p\in\cJ}(q_p-1)\frac{\rho(p)}p+
       \sum_{\substack{v_p\le T\\p\notin\cJ}}w_p\frac{\rho(p)}p .
\end{equation}

\subsect{The mean over angles}
The second sum is
$O_{P,T}(1+\log(2+|\eta|)+\log\log F)$.
On $v_p\le1/F$ when $F<U$, use
$w_p\le F v_p+\min(2,|\eta|v_p)$, Chebyshev's bound,
and \eqref{eq:primes} above $1/(1+|\eta|)$.
If $F=U$, there is at most one prime in this first
range. On $h<v_p\le T$ use \eqref{eq:primes} directly.
By the same splitting, the perturbation from
$2|\eta|+|\tau|$ in the first sum of \eqref{eq:angle}
costs $O_P(1+\log(2+|\eta|+|\tau|))$.

It remains to evaluate the contribution with
$B(x)=2(-\cos x)_+$. Uniformly for the frequencies
in question,
\begin{align}
  \sum_{p\in\cJ} B(\xi v_p)\frac{\rho(p)}p
       &=\int_{1/F}^{h}B(\xi v)\frac{\dd v}v
                                     +O_P(1+\log\log F)\notag\\
       &=\frac2\pi\log F+O_P(1+\log\log F).
                                                      \label{eq:mean}
\end{align}
For the first line omit $\log p\le(\log U)^4$ in
the sum and the corresponding part of the integral.
If this range occurs, $F\ge\sqrt U$ for $U$ large,
and the cost is $O_P(1+\log\log F)$ since $U/F\ge1$.
Above this range the variation of $B(\xi v)$ is
$O(1+U^5)$. Partial summation with the exponential
error of \eqref{eq:primes} gives the first line.
For the second use $|\xi|/F\ge1/2$ and the bounded
primitive of $B-2/\pi$.

It follows from \eqref{eq:angle} that
$H\ll_\eps(1+|\eta|+|\tau|)^C F^{2/\pi+\eps}$.
Integration in $\tau$ proves the bound for the
retained part.

\subsect{The remaining integers}
If $\log m_{\cJ}>\kappa U$, keep $\psi$ as it stands,
fix $a$ and sum over $bc=r$. Use \eqref{eq:ordinaryw}
off $\cJ$ and $\tau(r_{\cJ})$ on $\cJ$, where here
$\tau(n)$ is the divisor function. These are precisely
the choices in \eqref{eq:tail}. Its increased cost on
$\cJ$ contributes at most $O_P(1+\log F)$ to the logarithm.
We obtain a bound
\[
       \ll (1+|\eta|)^C F^{O_P(1)}
                     \exp(-\kappa(\log F)^2/12)+o(1).
\]
This completes the proof.
\end{proof}

\section{Rough quotients of quadratic values}
\label{sec:arithmetic}

\begin{proof}[Proof of Theorem~\ref{th:real}]
We use the change of window and the progression estimate of
\cite[Section~7]{Bands}. We give the changes since the
conclusion about rough quotients uses more than the final
overlap estimate there. In this section we count $n$ without
the factor $1/X$. All estimates also hold for $n$ restricted
to an interval in $[X,2X]$.

Write $P(n)=dr$, $H_n=\sqrt{P(n)}$ and
\[
           x=U-\log(r/H_n),\qquad u_d=1-x/U+O_P(1/U).
\]
We may replace the interval condition by a smooth weight
$\psi(x/U)$ of compact support. Indeed on a boundary
interval of length $\epsilon' U$ in $x$ the absolute
cost of pairs with $P^-(r)>e^{\delta U}$ is
$O_{P,\delta}(\epsilon' X)+o(X)$ at each fixed
$\epsilon'>0$. This follows from the local comparison
and volume bound in \cite[(3.2), (3.5)]{Bands}. The
length is multiplied by a probability $O_{P,\delta}(1/U)$.
It suffices by linearity to take $\psi$ nonnegative of
integral one. Put $\psi_U(x)=\psi(x/U)/U$, $\ell=\log L$.

\subsect{An invariant factor}
Choose $0<a_0<b_0<\eta$, $s=b_0-a_0$, $\upsilon=1-\theta$,
and $\beta$ as in \cite[(7.1)--(7.3)]{Bands}. In particular
\begin{equation}\label{eq:entropy}
                   (1-\eta)\log4+s h(\theta)>1.
\end{equation}
Set $K_0=L^\beta$, $H=\epsilon U$ with fixed
$0<\epsilon<\min(1,\delta)$ and $T_0=L/\ell^4$.
Use the good split primes in the two bands
\[
    \cB:\ L^{a_0}<\log p\le L^{b_0},\qquad
    \cC:\ D_1 U<\log p\le T_0,\qquad D_1>\max(T,2).
\]
Here $T$ is the fixed constant of Theorem~\ref{th:real}.
Let $j(v)$ count distinct primes of $\cB$ dividing $v$,
and remove all powers of these primes from $r$ to give
$r'$. Write $g_1$ for either $\mu$ or $\lambda$ and put
\[
       G(r)=U(-1)^{j(r)}g_1(r')\Phi_X(r')
                             \ind_{P^-(r')>e^{\delta U}} .
\]
Our summand is exactly
$f(d)G(r)\ind_{j(r)=0}\psi_U(x)$ for large $X$.
We may omit squares in $P(n)$ at primes in both bands.
Before weighting, the incidence count is
$O_P(X\exp(-L^{a_0})+e^{T_0})$ by counting roots
modulo $p^2$. Apply the divisor moments of \cite[(2.3)]{Bands}
and Cauchy's inequality to absorb the weights.

Now $f(d)G(r)$ is invariant on exchanging any of these
primes between $d$ and $r$. In $\cB$ the explicit sign
in $G$ compensates for the change of $f$. In $\cC$
the sign comes from $g_1$. Neither the absence in $r'$
nor $\Phi_X(r')$ is affected. Any zero caused by a square
outside the bands persists.

\subsect{Changing the window}
Among all assignments of the primes of $\cB$ in a group
with fixed $n$ and fixed parts outside the band, replace
$\ind_{j(r)=0}$ by $\theta^{j(r)}\upsilon^{j(d)}$.
Both have total mass one. By the same divisor moments
we can take $j(r)+j(d)\le\ell^2$. The displacement
in $x$ is at most $\ell^2 L^{b_0}$, while
$\norm{\psi_U'}_\infty\ll U^{-2}$. Counting each group
at the original assignment, with absence up to $e^H$
in $r$, the volume estimate gives a total cost
\[
             \ll XU\,\frac UH\,\frac{\ell^2 L^{b_0}}{U^2}
                                                     +o(X)=o(X).
\]
We next replace $\psi_U$ by $\psi_*(x)=\psi(x-U-\log K_0)$.

To justify this step, bound the invariant factor by
$U$ times the required absence in $r$ up to $e^H$
outside $\cB$, an event of probability $O_P(L^s/H)$.
There is no need to evaluate $\Phi_X$ in the local
comparison. Use \cite[(3.6)]{Bands} on the two bands
with the varying weights
\[
              \theta^{j(r)}\upsilon^{j(d)}(\psi_U(x)-\psi_*(x))
\]
and the majorants formed by replacing the difference
by the sum. In that formula the absolute value of each
group sum is distributed over the assignments in
proportion to their majorants. After applying the
volume bound and translating along the real line, the
assignments are uniform conditional on the lists and
the denominator cancels on averaging. If $j=j(r)+j(d)$,
the first band leaves $2^{-j}$ with expectation
$O_P(L^{-s})$. Thus the cost of the replacement is at most
\begin{equation}\label{eq:replace}
        O_{P,\epsilon,\psi}(X)
            \E\norm{\nu_\theta*\nu_{1/2}*(\psi_U-\psi_*)}_1+o(X).
\end{equation}
Conditional on the lists, $\nu_\theta,\nu_{1/2}$ are
the laws of sums of logarithms selected independently
with probabilities $\theta,1/2$ from the respective
bands. After weighting by $2^{-j}$ and normalizing, the
occurrences are independent with probabilities
$2/p+O(p^{-2})$ and $4/p+O(p^{-2})$, respectively,
as in \cite[(7.8)]{Bands}.

Only the lower endpoint of the second band has changed
in the estimate of this expectation. Its mean count
is still $2(1-\eta)\ell+O(\log\ell)$. In the proof of
\cite[(7.9)--(7.10)]{Bands}, changing the lower endpoint
in the integral of $2\cos(\xi t)/t$ from $2U$ to $D_1U$
costs at most $2\log(D_1/2)$ uniformly. The transform
of the difference of windows is still
$O_N(\min(1,U|\xi|)(1+|\xi|)^{-N})$ by equality of
integrals and smoothness. Thus the same count
restrictions and Plancherel estimate on a support
of length $O(L)$ give
\[
       \E\norm{\nu_\theta*\nu_{1/2}*(\psi_U-\psi_*)}_1
            \ll o(1)+L^{(1-(1-\eta)\log4-s h(\theta))/2+o(1)}
             =o(1)
\]
by \eqref{eq:entropy}.

\subsect{Progressions}
With the fixed window impose both restrictions in the
definition
\[
        D_t(v)=L^{s(1-t)}t^{j(v)}
             \ind_{|j(v)-ts\ell|\le\ell^{2/3}}
                          \qquad(t=\theta,\upsilon).
\]
The cost is $o(X)$ by the preceding positive comparison
with $\norm{\psi_*}_1=1$. The counts after assigning
primes have means $ts\ell+o(1)$ and variances $O(\ell)$.
Restore the omitted squares at negligible cost by the
same moment bound. The resulting summand is
\[
      V_0(r)\frac{G(r)}H\, D_\upsilon(d) f(d)\psi_*(x),
       \qquad
      V_0(r)=H L^{-s}D_\theta(r)
                    \ind_{p\nmid r\ \text{for all }p\le e^H,\ p\notin\cB}.
\]
Indeed the absence in $V_0$ is imposed by $G(r)$,
and $|G(r)/H|\le1/\epsilon$. Replace $H_n$ by $\sqrt A\,n$
at cost $o(X)$ by smoothness and the divisor moments.
The window is now $\psi(\log(\sqrt A(n/X)/(r/(X/K_0))))$.
Insert a smooth compact cutoff in these two positive
variables equal to one on the relevant region. Take
the absolute value on each progression for a root of
$P$ modulo $r$, keeping $G(r)/H$ outside. This is
bounded by $1/\epsilon$ times the sum in
\cite[Proposition~7.1, (7.6)]{Bands} with constant
periodic weight. The proposition gives $o(X)$ uniformly
in $\Phi_X$. Removing the smoothing at the endpoints
completes the proof.
\end{proof}

\section{How far the divisibility tests must go}
\label{sec:separation}

Put $\Delta=\max(W,2Z)$. The domain in \eqref{eq:D}
is unchanged if $W$ is increased to $\Delta$. We first
explain why the tests by themselves can allow any
limiting mean sign for Liouville. We then impose the
additional cancellations in Theorem~\ref{th:sharp}.

\subsect{Weights with any mean Liouville sign}
Use the sequence $A_m^0$ of Section~\ref{sec:baseline}.
Estimates \eqref{eq:base}, \eqref{eq:basef} and
\eqref{eq:unit} show that the weights
\[
                A_m^0(1+\vartheta\lambda(m)),\qquad
                                      -1\le\vartheta\le1,
\]
satisfy $\cD(Z,W)=o(1)$ whenever $\Delta\to\infty$.
Indeed in the signed term use complete multiplicativity
and sum $(1+j)\exp(-c\sqrt j)$ over integers
$j\ge\Delta-1$. Their mean Liouville sign tends to
$\vartheta$. For example one can take $Z=W=U$.

With $A_m^0$ alone, both mean signs tend to zero.
Taking $Z=0,W=U$ in Theorem~\ref{th:rough} now shows that
both rough sums tend to zero as well.

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
Assume $\Delta/U\to\infty$. Put
\[
  W'=\min(\Delta,L),\qquad U'=\sqrt{UW'},\qquad
  D_0=\left(\frac{W'}{1+2U'}\right)^{1/4},\qquad
  T'=\frac{W'}{D_0^2},\qquad V'=\frac{W'}{D_0}.
\]
We have $U'/U\to\infty$, $D_0\to\infty$,
$T'/U'\to\infty$, $V'/T'=D_0$ and $V'=o(L)$.

Choose a $C^1$ function $\psi_0$ valued in $[0,1]$,
zero up to one and one from two onwards. Independently
mark each distinct prime of $m$ with probability
\[
              h_p=\psi_0((\log p)/T')\psi_0(V'/\log p).
\]
Let $J(m)$ count the marks and put
\[
 \begin{split}
     M&=\sum_p h_p\rho(p)/p=\log(V'/T')+O_P(1),\\
     r_0&=\PP(\Poi(2M)\le 3M/2),\qquad
     F(m)=\frac{\PP(J(m)\le3M/2)-r_0}{1-r_0}.
 \end{split}
\]
Here the probabilities are taken only to define
the deterministic weights. As $M\to\infty$, $r_0\to0$
and $|F|\le1$ for large $X$. Set
\[
                 A_m=A_m^0(1+\vartheta\lambda(m)F(m)).
\]
By \cite[Theorem~5.1]{Near} with parameters $U',W'$ and
weights divided by $X$, these weights have all the required
properties except for the assertion about rough quotients,
which we prove next. Indeed the range in \eqref{eq:D}
lies inside the range there for the sum of absolute
errors over pairs, and $U'$ eventually exceeds every
fixed multiple of $U$.

It is enough to prove
\begin{equation}\label{eq:absF}
       \sum_m A_m^0\sum_{\substack{ar=m,\ u_a\in I\\
                     P^-(r)>e^{\delta U}}}|F(m)|=o(1).
\end{equation}
The same sum without $|F|$ is bounded by the positive
assertion of Theorem~\ref{th:rough}. We can omit pairs
with a prime of the marking range in both factors.
For such a prime $p$, the local weights give
$w(ar)\ll_P w_*(a/p)w_*(r/p)$, enlarging the constant
in the auxiliary weight of \cite[Section~3]{Near}
if necessary. Summing first in $r/p$ and then in $a/p$
gives a cost $O_{P,I}((1+U)/p^2)$. The sum over
$p\ge e^{T'}$ is negligible.

Take $z=3/4$ and $G(n)=\prod_{p\mid n}(1-(1-z)h_p)$.
On the remaining pairs $\E z^{J(m)}=G(a)G(r)$.
We estimate the latter positive product on all pairs
in \eqref{eq:absF}. Apply the upper sieve from
Section~\ref{sec:sieve} with $y=e^{V'}=X^{o(1)}$ to
the two products of exclusions, including absence
in $r$. Although $a$ may exceed $X$, we can use
\eqref{eq:base} directly for $a=X^{1+o(1)}$ and the
second index $d\le X^{o(1)}$. The errors summed in
absolute value are $O_P(X^{-c})$ for some $c>0$
by submultiplicativity and the mean bound for $w_*$.
One can first take the upper polynomial on $r$,
then apply the upper bound on $a$ in the reference by
\eqref{eq:given}. Its indices are also $X^{o(1)}$, so
\eqref{eq:harmonic} retains a fixed power saving. The
resulting estimate is
\begin{align}
 &\sum_m A_m^0\sum_{\substack{ar=m,\ u_a\in I\\
                     P^-(r)>e^{\delta U}}}G(a)G(r)\notag\\
 &\qquad\le (1+o(1))c_P U|I|
          \prod_{p\le e^{\delta U}}Z_p^{-1}
           \exp\big(-2(1-z)M+o(1)\big)+O_P(X^{-c}).
                                                   \label{eq:twice}
\end{align}
The linear term at a marking prime is
$-2(1-z)h_p\rho(p)/p$ by \eqref{eq:law}, with the
remaining terms $O_P(p^{-2})$. The initial product
is $O_{P,\delta}(1/U)$.

Finally $\PP(J(m)\le3M/2)\le z^{-3M/2}\E z^{J(m)}$.
After multiplication of \eqref{eq:twice} by $z^{-3M/2}$
the coefficient of $M$ in the exponential is
$-2(1-z)-(3/2)\log z<0$. The power saving absorbs this
multiplier as $M=O(\log L)$. Since $r_0\to0$ this proves
\eqref{eq:absF}, and the result follows.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, computation
and internal reviews. The proofs are proposed arguments.
The accompanying file \texttt{Rigidity.lean} proves seven
lemmas, including a finite identity for moving a point,
bounds on powers and a second moment bound for symmetric
tests. The file \texttt{rigidity\_checks.py} tests finite
identities and normalizations. The analytic passage to
the limit and the main theorems have no formal verification
here. No part is claimed to have been verified and understood
by a human.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.7pt}{13.1pt}\selectfont
\interlinepenalty=10000

\endgroup

\end{document}